\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,left=27mm,right=27mm,top=25mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{microtype,booktabs,array,longtable,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Prime-field normal forms and exact amplification of primitive inertia},pdfauthor={Chunqing Liu and Chuyu Liu},pdfsubject={Algebraic cycles on fourfolds; CC BY 4.0},pdfkeywords={Hodge standard conjecture, algebraic cycles, numerical equivalence, primitive intersection form, Chow correspondences, Lefschetz pencils, positive characteristic}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{assumption}[theorem]{Input}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\newcommand{\PP}{\mathbb P}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\Pic}{\operatorname{Pic}}

\newcommand{\rad}{\operatorname{rad}}

\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\cl}{\operatorname{cl}}
\newcommand{\Tdiv}{\mathrm{(T_{div})}}

\allowdisplaybreaks[2]
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.1em}
\setlist[itemize]{leftmargin=1.6em}
\title[Prime-field normal forms and primitive inertia]{Prime-field normal forms and exact amplification\texorpdfstring{\\}{ }of primitive inertia}
\author{Chunqing Liu}
\author{Chuyu Liu}
\date{}
\thanks{\copyright\ 2027 Chunqing Liu and Chuyu Liu. This work is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\begin{document}
\begin{abstract}
We give two geometric constructions for the numerical primitive middle form of a smooth projective fourfold in positive characteristic. First, its negative index can be retained on a fourfold over the algebraic closure of the prime field. A negative direction can then be normalized on a geometrically integral fourfold over the prime field whose canonical bundle is very ample, with rational self-intersection $-1$ and primitivity against every geometric divisor. Second, for a specified polarized fourfold $X$ and every positive multiple $n$ of four, we construct a smooth fourfold $Y_n\subset X^n$ with a free involution and actual self-dual Chow projectors. Its anti-invariant primitive form splits as $n/2$ positively scaled copies of the original form and an explicitly projected residual form. For a quotient Lefschetz pencil, assuming the divisor Tate theorem in its publicly stated general-field scope, we identify the admissible lift-intersection pairing on the full homologically trivial generic Chow kernel, and its negative index is exactly $n\nu(X)/2+r_n$, with $r_n\geq0$. Vertical corrections preserve specified generic Chow classes and have an explicit Schur-complement Gram matrix. The prime-field reduction need not preserve the original marked cycles. No upper bound for the residual index or general positivity conclusion is obtained.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:introduction}

The Hodge standard conjecture, originating in Grothendieck's programme on algebraic cycles \cite{Grothendieck1969}, predicts positivity of a signed primitive intersection form. We study its numerical codimension-two form on fourfolds, not the rational Hodge conjecture over $\mathbb C$. The numerical Hodge sign question for a fourfold concerns the intersection form on middle cycles orthogonal to $hD$ for a fixed ample class $h$ and every divisor class $D$. If a negative direction exists, a geometric construction can either retain that direction or introduce new ones. To use such a construction, one must distinguish these two contributions and specify the level at which the original cycles survive. We establish an exact separation for an equivariant complete intersection and, independently, a normal form for a possible negative direction over the prime field.

\subsection{The numerical form and the two constructions}

Let $k$ be an algebraically closed field of characteristic $p>0$. For a smooth projective integral variety $X$, let $N^i(X)$ denote the rational space of codimension-$i$ cycles modulo numerical equivalence. On a fourfold put
\begin{equation}\label{eq:intro-primitive}
 q_X(z,w)=\deg_X(zw),\qquad
 P_h^2(X)=\{z\in N^2(X):\deg_X(zhD)=0\text{ for all }D\in N^1(X)\},
\end{equation}
where $h$ is an ample rational divisor class. All divisor tests in this paper are geometric: after descent to a smaller field, the condition is imposed after base change to an algebraic closure.

The divisor index theorem gives the orthogonal decomposition
\begin{equation}\label{eq:intro-signature}
 N^2(X)=hN^1(X)\mathbin{\perp}P_h^2(X),\qquad
 \nu(X):=n_-(P_h^2(X))=n_-(q_X)-\rho(X)+1.
\end{equation}
Here $\rho(X)=\dim_\Q N^1(X)$ and $n_-$ is the negative index of a rational form after extension to $\R$. The primitive form is nondegenerate, and $\nu(X)$ does not depend on $h$. Thus $\nu(X)=0$ is equivalent to positive definiteness of this numerical primitive form. The signature criterion and its polarization independence are classical in this setting; compare \cite[Proposition~3.15]{Ancona2021}. Our relative-inertia terminology follows \cite{LiuLiu2027}.

Our first construction decreases the transcendence degree of the ground field without decreasing $\nu$. It passes through a smooth fivefold over a curve and then a smooth ample fourfold section. The auxiliary section has enough additional negative divisor directions to account for its Picard rank, so a retained negative index remains after taking the primitive complement. In particular, it does not require a closed specialization on which the original cycle stays primitive. Iteration gives the following normal form, proved in Section~\ref{sec:prime-field-normal-form}.

\begin{theorem}[Prime-field normal form]\label{thm:intro-prime}
Fix a prime $p$. There exists a smooth projective fourfold over an algebraically closed field of characteristic $p$ with $\nu>0$ if and only if there are a smooth projective geometrically integral fourfold $V/\F_p$ and $u\in\CH^2(V)_\Q$ such that $K_V$ is very ample and
\begin{equation}\label{eq:intro-normal}
 \deg_V(u^2)=-1,\qquad
 \deg_{V_{\overline{\F}_p}}(u\,K_V\,D)=0
 \quad\text{for every }D\in N^1(V_{\overline{\F}_p}).
\end{equation}
Before normalizing the single direction, the descent to $\overline{\F}_p$ can retain the full original negative index.
\end{theorem}

The second construction starts with a specified pair $(X,L)$ over $k$ and does retain its specified primitive Chow classes. Write $h=c_1(L)$, take $n=2m$ divisible by four, and let $\sigma$ exchange the factors in each of the $m$ pairs of $X^n$. For a sufficiently large even integer $b$, set $c=4n-4$. We construct a smooth complete intersection $Y_n\subset X^n$ of $c$ invariant sections of $(\boxtimes L)^b$, with free $\sigma$-action, full Picard restriction, and finite flat generically \'etale projections to every factor. Put
\begin{equation}\label{eq:intro-degree}
 H_n=c_1((\boxtimes L)|_{Y_n}),\qquad
 e_n=b^c\frac{c!}{(4!)^{n-1}}\bigl(\deg_X h^4\bigr)^{n-1}.
\end{equation}
The superscript minus denotes the $-1$ eigenspace of $\sigma^*$ on rational cycle groups. This is meaningful also when $p=2$.

\begin{theorem}[Actual splitting and residual inertia]\label{thm:intro-splitting}
For every $(X,L)$ and every $n\in4\Z_{>0}$, one can choose $Y_n$ as above, together with actual rational Chow correspondences and a self-dual Chow idempotent $Q_n$, so that
\begin{equation}\label{eq:intro-splitting}
 (P_{H_n}^2(Y_n)^-,q_{Y_n})\simeq
 \mathop{\perp}_{j=1}^{n/2}(P_h^2(X),2e_nq_X)\mathbin{\perp}(R_n,q_{Y_n}),
 \quad R_n=(Q_n)_*N^2(Y_n).
\end{equation}
Each displayed numerical copy is induced by an actual Chow retract with source $(X,\widehat P_X,0)$. The residual form is nondegenerate and
\begin{equation}\label{eq:intro-residual}
 n_-(P_{H_n}^2(Y_n)^-)=\frac n2\nu(X)+r_n,
 \qquad r_n=n_-(R_n,q_{Y_n})\in\Z_{\geq0}.
\end{equation}
For an actual Chow class with numerically primitive image, the embedding of the $j$-th copy is the difference of its pullbacks through factors $2j-1$ and $2j$.
\end{theorem}

The Chow projectors in this statement are not asserted to be cohomological middle-degree projectors. They are actual self-dual idempotents whose actions on numerical middle cycles have the specified images. Their exact construction, including the terms needed for identities in Chow rather than only modulo numerical equivalence, is given in Theorems~\ref{thm:chow-amplification} and~\ref{thm:residual-splitting}. The residual $R_n$ is consequently defined by a geometric correspondence, rather than by choosing an unspecified vector-space complement.

\subsection{The generic Chow pairing}

The quotient $Y_n/\langle\sigma\rangle$ is smooth and projective, with a descended ample line bundle. A sufficiently positive Lefschetz pencil on the quotient pulls back to a pencil on $Y_n$. Blow up its smooth connected base surface to obtain
\begin{equation}\label{eq:intro-pencil}
 \widetilde Y_n\xrightarrow{\beta_n}Y_n,
 \qquad f_n:\widetilde Y_n\longrightarrow\PP^1_k.
\end{equation}
Every singular fibre is integral with ordinary quadratic singularities; its nodes occur in pairs exchanged by $\sigma$. The characteristic-two case is included. Let $T_{\eta,n}$ be the smooth threefold over $k(\PP^1)$ at the generic point, and fix $\ell\ne p$. Define the actual Chow subgroup
\begin{equation}\label{eq:intro-kernel}
 A^-_{\eta,n}=
 \ker\!\left(\CH^2(T_{\eta,n})_\Q
   \xrightarrow{\cl_\ell}H^4(T_{\bar\eta,n},\Q_\ell(2))\right)^-.
\end{equation}
The source cycles are defined over the arithmetic generic field $k(\PP^1)$; the target cohomology is geometric. These conventions are not interchanged below.

For the comparison with the full homological kernel, we use precisely the following external input.

\begin{assumption}[Divisor Tate input]\label{input:Tdiv}
For a finitely generated field $K/\F_p$, a smooth proper variety $W/K$, and $\ell\ne p$, the map
\begin{equation}\label{eq:Tdiv}
 c_1:\Pic(W)\otimes_\Z\Q_\ell
 \longrightarrow H^2(W_{\bar K},\Q_\ell(1))^{\Gal(\bar K/K)}
\end{equation}
is surjective. We denote this statement by $\Tdiv$ and use the Main Theorem of \cite{OpenAITate} in exactly this scope.
\end{assumption}

No assertion about all codimension-two Tate classes, numerical versus homological equivalence for middle cycles, or a middle-dimensional sign is included in this input. The geometric complete intersection and the Chow splitting of Theorem~\ref{thm:intro-splitting} do not use it.

\begin{theorem}[Exact generic index]\label{thm:intro-generic}
Assume $\Tdiv$. The admissible lift-intersection construction defines a rational symmetric pairing $h_{f_n}$ on all of $A^-_{\eta,n}$. Its quotient by its radical is finite-dimensional and nondegenerate, and
\begin{equation}\label{eq:intro-index}
 I_n:=n_-(A^-_{\eta,n}/\rad(h_{f_n}|_{A^-_{\eta,n}}),h_{f_n})
       =\frac n2\nu(X)+r_n.
\end{equation}
If $Z_a\in\CH^2(X)_\Q$ are specified primitive representatives with negative-definite Gram matrix $G$, their pairwise pullback differences restrict to linearly independent actual classes of $A^-_{\eta,n}$. Vertically correcting their spreads does not change these generic Chow classes. If $B$ is the positive Gram matrix of a complement to the anti-invariant vertical radical and $C$ is the matrix of cross-intersections, the corrected Gram matrix is
\begin{equation}\label{eq:intro-schur}
 2e_n(\mathrm{Id}_{n/2}\otimes G)-CB^{-1}C^{\mathsf t}.
\end{equation}
It remains negative definite. No unchanged isometry or Chow retraction on the generic threefold is asserted.
\end{theorem}

The index identity follows from three calculations: the vertical form at a node is a square; the vertical radical is generated by the fibre class times divisors of $Y_n$; and the exceptional part of the base-surface blowup is positive definite in the anti-invariant sector. The first is unconditional. Identifying the radical and the full kernel uses $\Tdiv$. The resulting Witt reduction removes exactly the anti-invariant divisor directions. Theorem~\ref{thm:flagship-inertia} proves the statement with all these terms present.

\subsection{What the index formula decides}

The nonnegative residual in \eqref{eq:intro-index} cannot cancel a retained negative direction. However, the formula is not an upper bound. For a fixed $X$ and a chosen sequence of permitted constructions with $n\longrightarrow\infty$,
\begin{equation}\label{eq:intro-fixed-quantifiers}
 I_n=o(n)\quad\Longleftrightarrow\quad
 [\nu(X)=0\ \text{and}\ r_n=o(n)].
\end{equation}
In particular, an independently established inequality $I_n<n/2$ for just one permitted construction would force $\nu(X)=0$. Positivity on this particular $X$ does not bound the residuals of all its constructed fourfolds. Quantified over every smooth projective fourfold, the existence of such a sublinear sequence is equivalent to universal numerical fourfold positivity: the converse then applies positivity to each $Y_n$ itself. A proof of sublinearity would therefore require additional control of the geometric residual. We supply neither that control nor a negative example.

There is a precise limit to combining the constructions. The field-descent step in Theorem~\ref{thm:intro-prime} can replace its marked negative primitive basis. Applying Theorem~\ref{thm:intro-splitting} to its output $V_{\overline{\F}_p}$ retains the cycles chosen on that output, with main term $n\nu(V_{\overline{\F}_p})/2$. It does not retain a specified original cycle on an arbitrary starting $X$. Section~\ref{sec:interface} records the valid sequential consequence and the stronger compatibility that is not proved.

\subsection{Relation to previous work}

The ordinary divisor index theorem, Lefschetz theorems, projective-bundle formulas, and intersection theory used here are classical; see \cite{Fulton,SGA2,SGA7II}. Ancona proved the numerical Hodge standard conjecture for abelian fourfolds \cite[Theorem~1.3]{Ancona2021}; the later signature congruences for CM-liftable varieties in \cite{AnconaMarmora2025} illustrate a different approach. Neither such special-case positivity nor a signature congruence is the objective here. Our fourfolds need not be of abelian type or admit CM liftings. Avoiding a fixed locus by invariant complete intersections belongs to the Godeaux--Serre construction \cite[\S20, Proposition~15]{Serre1958}. The standard existence of motivic retracts over a single projective surjection also appears in Vial \cite[Theorem~1.4 and Proposition~1.5]{Vial2013}. We instead impose simultaneous compatibility with the original external-product polarization, the entire Picard group, all finite projections, and explicit mutually orthogonal Chow retractions. Addition of negative indices after an orthogonal splitting is linear algebra; the substantive assertion is the actual splitting with these compatibilities.

Ancona's Proposition~3.16 and Remark~3.17 \cite{Ancona2021} recall a classical finite-field reduction via smooth proper specialization under the stated K\"unneth and Lefschetz assumptions for the motivic primitive decomposition. The assertion of Theorem~\ref{thm:intro-prime} is different: it retains a numerical negative index by replacing the variety through smooth ample sections of fivefolds, without invoking those standard conjectures; the normalized output has very ample canonical bundle and a rational Chow cycle over $\F_p$. We do not claim the idea of finite-field reduction itself as new. Our earlier paper \cite{LiuLiu2027} proves monotonicity of numerical primitive inertia under surjective generically finite morphisms and invariance under projective birational morphisms, together with a genus-zero common-source construction and numerical positivity for uniruled fourfolds. These are not new assertions of this article. The fivefold-section argument here uses the same nested-radical method, but its geometric purpose is to reduce the field of definition while retaining the negative index. Its final negative class and Picard calculation are included in full.

The pairing itself is an existing construction: after taking degree, our admissible lift-intersection pairing agrees with Kahn's model pairing \cite[Definition~2.2, Proposition~2.8, and Definition~2.10]{KahnHeights}. In particular, the public preprint \cite[Theorems~B and C]{HeightCorrection2026} already describes the vertical Schur-complement correction, the full-radical obstruction on a larger domain, and the ordinary-node square for a single-node Lefschetz pencil in characteristic different from two. Its Section~1.7 also records the full homologically trivial height domain and height isometry in the case of abelian Lefschetz pencils, referring to Theorem~17.3 of Tome II.B; the positive-characteristic sign at that stage is conditional on the cited standard-conjecture hypotheses. Its companion \cite[Theorems~A and C]{HeightCovers2026} studies the new part arising under finite covers of the base of an abelian pencil. We make no novelty claim for these correction mechanisms. Here we identify the full vertical radical and compute the exact minus-sector index on our common equivariant fourfold carrier, including paired nodes and characteristic two. This is not a generic base-cover theorem for abelian pencils. Zhang's positivity theorem \cite{ZhangHeights} concerns characteristic zero under its stated hypotheses; it does not provide the missing positive-characteristic sign. We do not claim novelty for defining a height pairing or for its independence of the chosen admissible spread.

Chen \cite[Theorem~1.3 and Corollary~9.1]{Chen2027} states the cohomological Hodge standard conjecture and codimension-two numerical positivity in every dimension at least four, together with numerical--$\ell$-adic homological equivalence in codimension two. We record the scope of that public statement and do not use its proof as an input. We make no priority claim for a general positivity conclusion. Our results describe actual correspondences, retained classes, and residual intersection forms independently of that sign assertion.

Theorem~\ref{thm:intro-generic} explicitly assumes the divisor theorem stated in \cite{OpenAITate}, pinned to the revision recorded in the bibliography. This is an external input; in particular our argument does not prove it, and the generic index theorem retains its precise conditional formulation.

\subsection{Cycle and correspondence conventions}

All Chow groups and numerical groups have rational coefficients unless stated otherwise. We distinguish an actual rational algebraic cycle, its Chow class, its numerical class, and its \'etale cohomology class. Whenever a numerical class is used in a Chow construction, a representative is chosen explicitly; no canonical section of the Chow-to-numerical map is assumed. Equality of Chow correspondences is stronger than equality of their actions on numerical groups, and we specify which assertion is used.

For smooth fourfolds, a degree-zero correspondence belongs to $\CH^4(X\times Y)_\Q$, acts by pullback, intersection, and pushforward, and has transpose obtained by interchanging the factors. The graph of a map acts by pushforward, and its transpose by pullback. Rational idempotents such as $(1-\sigma^*)/2$ act on rational cycle groups also in characteristic two; they do not invoke averaging in the ground field. Every sign statement concerns a rational intersection matrix extended to $\R$, never an ordering of $\Q_\ell$.

\section{A prime-field normal form for a negative direction}
\label{sec:prime-field-normal-form}

Throughout this section all Chow groups have rational coefficients.  For a
smooth projective geometrically integral fourfold $X$ over an algebraically
closed field and an ample class $h$, put
\[
 P_h(X)=\{z\in N^2(X)_{\mathbb Q}:\deg_X(hzD)=0
                  \text{ for every }D\in N^1(X)_{\mathbb Q}\}.
\]
The divisor index theorem gives the orthogonal decomposition
\begin{equation}
 N^2(X)_{\mathbb R}=hN^1(X)_{\mathbb R}\mathbin{\perp}P_h(X)_{\mathbb R},
 \qquad
 \nu(X)=n_-(N^2(X)_{\mathbb R})-\rho(X)+1=n_-(P_h(X)_{\mathbb R}).
 \label{b:inertia-identity}
\end{equation}
Here the form on $N^2$ is the intersection form.  The equality, and hence
polarization independence of $\nu$, is the numerical bookkeeping already
consistent with the classical signature criterion in \cite[Proposition~3.15]{Ancona2021} and used in \cite{LiuLiu2027}.  In particular the primitive form is
nondegenerate.  Its failure to be positive definite is equivalent to the
existence of a rational negative vector.  A negative subspace of maximum
dimension can be chosen over $\mathbb Q$ and represented by actual rational
cycles.

\begin{theorem}[Prime-field normal form]
\label{b:primefield-normal-form}
Fix a prime $p$.  The following conditions are equivalent.
\begin{enumerate}
\item There is a smooth projective integral fourfold $X$ over an
algebraically closed field of characteristic $p$ with $\nu(X)>0$.
\item There are a smooth projective geometrically integral fourfold
$V/\mathbb F_p$ with very ample canonical bundle and a class
$u\in\mathrm{CH}^2(V)_{\mathbb Q}$ such that
\begin{equation}
 \deg_V(u^2)=-1,
 \qquad
 \deg_{V_{\overline{\mathbb F}_p}}
       \bigl(K_VuD\bigr)=0
 \quad\text{for every }D\in
             N^1(V_{\overline{\mathbb F}_p})_{\mathbb Q}.
 \label{b:normal-form-identities}
\end{equation}
\end{enumerate}
The negative line in (2) is the image, on codimension-two Chow groups, of
the self-transpose idempotent
$-u\times u\in\mathrm{CH}^4(V\times V)_{\mathbb Q}$, defined over
$\mathbb F_p$.
\end{theorem}

The ground-field reduction needed for this theorem also retains the full
negative dimension.  Its proof is given below because the quantifier over
all geometric divisors is essential.

\begin{proposition}[Reduction to the algebraic closure of the prime field]
\label{b:prime-closure-reduction}
Let $X$ be a smooth projective integral fourfold over an algebraically
closed field of characteristic $p>0$.  There is a smooth projective
integral fourfold $X_0/\overline{\mathbb F}_p$ with very ample $K_{X_0}$
such that
\[
                         \nu(X_0)\geq\nu(X).
\]
One can take $X_0$ to be a smooth very ample divisor on a smooth projective
fivefold that maps onto a smooth projective curve.
\end{proposition}

\subsection{Three preparatory facts}

\begin{lemma}[Generated presentations of marked cycles]
\label{b:generated-presentation}
Let $X$ be smooth projective over a field, let $h$ be a very ample integral
divisor, and let $z\in\mathrm{CH}^2(X)_{\mathbb Q}$.  There are globally
generated vector bundles $U,Q$, with $\operatorname{rank}Q>0$, and an exact
sequence
\[
              0\longrightarrow Q^\vee\longrightarrow
              \mathcal O_X^{\oplus N}\longrightarrow U
              \longrightarrow0
\]
such that
\[
             c_1(U)=t h,\qquad c_2(U)=a h^2+bz,
             \qquad t>0,\quad b\ne0.
\]
The equalities hold in rational Chow groups.
\end{lemma}

\begin{proof}
Clear the denominators of a cycle representing $z$ and take the corresponding
signed sum of structure sheaves of codimension-two integral subvarieties.
As an element $\xi$ of $K_0(X)$ it has rank zero and trivial determinant,
and the leading-term formula gives
$\operatorname{ch}_2(\xi)=bz$ for a nonzero integer $b$; see
\cite[Chapter~15]{Fulton}.  Triviality of the determinant can also be
seen by restricting outside the codimension-two supports and extending a
trivialization across them on the regular scheme $X$.

Write $\xi=[B]-[R]$ with $B,R$ vector bundles.  For a sufficiently large
integer $n$, global generation of $R^\vee(nh)$ gives an inclusion
$R\hookrightarrow\mathcal O_X(nh)^{\oplus s}$ with locally free quotient
$A$.  Consequently
\[
 [(B\oplus A)(-nh)]-s[\mathcal O_X]
                         =\xi\otimes\mathcal O_X(-nh).
\]
The right side still has rank and first Chern character zero and second
Chern character $bz$.  After adding trivial summands, the bundle on the
left has some positive rank $r$, trivial determinant, and second Chern
class $-bz$.  Twist it by $mh$ for sufficiently large positive $m$ to get a
globally generated bundle $U$.  Then
\[
 c_1(U)=rmh,\qquad
 c_2(U)=\binom r2m^2h^2-bz.
\]
Choose a generating surjection onto $U$ and add a redundant generator so
that its kernel has positive rank.  The dual of the kernel is globally
generated by the dual exact sequence.  It is the required $Q$.
\end{proof}

\begin{lemma}[A zero case of the mixed divisor index theorem]
\label{b:mixed-index}
Let $Z$ be smooth projective over an algebraically closed field, with
$\dim Z=s\ge2$, and let $A_1,\ldots,A_{s-2}$ be nef rational divisor
classes.  The form
\[
        (D,E)\longmapsto\deg_Z(A_1\cdots A_{s-2}DE)
\]
has at most one positive direction.  If $P$ has positive square for this
form, then a vector $D$ perpendicular to $P$ with square zero lies in the
radical of the whole form.
\end{lemma}

\begin{proof}
Replace each nef class by $A_i+\epsilon A$, where $A$ is ample and
$\epsilon>0$ is rational.  After taking positive multiples, the weights
are represented by a smooth complete intersection surface.  The ordinary
surface index theorem gives at most one positive direction.  Passing to
the limit preserves this bound.  The perpendicular of a positive vector
is negative semidefinite; a zero-square vector in a negative semidefinite
space is in its radical.  Splitting off the positive vector proves the
last assertion.
\end{proof}

\begin{lemma}[Divisor control on sufficiently positive smooth sections]
\label{b:picard-sections}
Let $Z$ be smooth projective and geometrically integral of dimension at
least five over a field, and let $D$ be a smooth ample effective divisor.
Suppose, after base change to an algebraic closure, that
\begin{equation}
 H^i(Z,\mathcal O_Z(-tD))=0
       \qquad(1\le i\le3,\ t\ge1).
 \label{b:negative-twist-vanishing}
\end{equation}
Then $D$ is geometrically integral and
$\operatorname{Pic}(Z_{\bar k})\to\operatorname{Pic}(D_{\bar k})$
is an isomorphism.  If $H$ is very ample, these conclusions apply to every
smooth member of $|bH|$ for all sufficiently large $b$.  Over a finite
field such smooth members exist for all sufficiently large $b$.
\end{lemma}

\begin{proof}
Work over the algebraic closure.  The divisor sequence and
$H^1(Z,\mathcal O_Z(-D))=0$ give $H^0(D,\mathcal O_D)=\bar k$.
Thus $D$ is connected, and its smoothness makes it integral.  Applying the
divisor sequence to every negative power gives
\[
 H^1(D,\mathcal O_D(-tD))=H^2(D,\mathcal O_D(-tD))=0
                            \qquad(t\ge1).
\]
The smooth ambient scheme has the required depth and parafactorial local
rings.  The Picard conclusion follows from
\cite[Expos\'e~XII, Corollaire~3.6]{SGA2}.
For $D\sim bH$, Serre duality and Serre vanishing give
\eqref{b:negative-twist-vanishing} simultaneously for every $t\ge1$ once
$b$ is large enough.  Over a finite field, apply
\cite[Theorem~1.1]{Poonen2004} to the embedding defined by $H$; its
positive-density conclusion supplies smooth sections in every sufficiently
large degree.
\end{proof}

\subsection{Descent by sections of an altered fivefold}

\begin{proposition}[One-step transfer]
\label{b:fivefold-transfer}
Let $k_0$ be algebraically closed of characteristic $p>0$, let $C/k_0$ be a
smooth projective integral curve, and write $E=k_0(C)$.  Let $X_E$ be a
smooth projective geometrically integral fourfold with a very ample
integral class $h$.  Suppose that
$z_1,\ldots,z_r\in\mathrm{CH}^2(X_E)_{\mathbb Q}$ have negative-definite
intersection matrix and are primitive against every geometric divisor.
There are a smooth projective integral fivefold $W/k_0$, a dominant map
$f:W\to C$, and a fixed very ample divisor $L$ on $W$ such that every smooth
integral member
\[
                      Y_m\in|L+mF|
\]
has $K_{Y_m}$ very ample and $\nu(Y_m)\ge r$ for all sufficiently large
integers $m$.  Here $F$ is the entire fibre divisor over a fixed point of
$C$, including its scheme multiplicities.
\end{proposition}

\begin{proof}
\emph{Global bundles and fibre identities.}
Apply Lemma~\ref{b:generated-presentation} to each marked cycle, obtaining
\begin{equation}
 c_1(U_i)=t_i h,\qquad c_2(U_i)=a_i h^2+b_i z_i,
                 \qquad t_i>0,\quad b_i\ne0.
 \label{b:mark-bundles}
\end{equation}
Spread the embedding defined by $h$, these generated bundles, their
generating sequences, and the indicated rational equivalences over a
nonempty open of $C$.  Take the graph in the product over $C$ of the
projective space of the embedding and the Grassmannians for the generating
quotients, and then its integral projective closure.  By the alteration
theorem \cite[Theorem~4.1 and Remark~4.2]{deJong1996}, this closure admits
a smooth integral projective alteration $W/k_0$.  The generic fibre
$W_E$ is integral and has a proper generically finite surjection
$g:W_E\to X_E$ of some degree $\delta>0$.

Let $P$ be the pullback to $W$ of the projective hyperplane and let
$\widehat U_i,\widehat Q_i$ be the pulled-back universal bundles.  They
are globally generated and $P$ is nef.  Put
\[
              Z_i=\frac{c_2(\widehat U_i)-a_iP^2}{b_i}
                  \in\mathrm{CH}^2(W)_{\mathbb Q}.
\]
The fibre divisor $F$ is nef and satisfies $F^2=0$ numerically.  Proper
pushforward to $C$ evaluates intersections against $F$ on the generic
fibre, and the projection formula gives
\begin{align}
 FP^4&=\delta\deg_{X_E}(h^4)>0,\label{b:fibre-positive}\\
 FZ_iZ_j&=\delta\deg_{X_E}(z_i z_j),\label{b:fibre-gram}\\
 FZ_iPD&=0\quad(D\in N^1(W)_{\mathbb Q}),\label{b:fibre-primitive}\\
 F\bigl(c_1(\widehat U_i)-t_iP\bigr)D_1D_2D_3&=0
          \quad(D_j\in N^1(W)_{\mathbb Q}).\label{b:fibre-c1}
\end{align}
For \eqref{b:fibre-primitive}, push the divisor cycle
$D|_{W_E}$ to $X_E$.  The result is a divisor cycle or zero, and is
Cartier on the smooth target.  Its pairing with $hz_i$ vanishes by the
assumed primitivity.  These operations use Chern classes and the
fundamental cycle of $W_E$; they do not require that this generic fibre
be smooth or geometrically integral.  Inseparable generic degree is
included in $\delta$.

Choose $L$ so positive that $L$ and $K_W+L$ are very ample and
\begin{equation}
            R^if_*\mathcal O_W(K_W+nL)=0
                         \qquad(i>0,\ n\ge1).
 \label{b:relative-serre}
\end{equation}
Relative Serre vanishing permits one fixed choice for all $n\ge1$.

\emph{Three nested divisor forms.}
On $V_1=N^1(W)_{\mathbb Q}$ consider
\[
         G_j(D,T)=FP^{2-j}L^jDT\qquad(j=0,1,2).
\]
Each form has at most one positive direction by
Lemma~\ref{b:mixed-index}, and $P$ has positive square for each: take a
positive rational $\epsilon_0$ for which $L-\epsilon_0P$ is ample and use
\eqref{b:fibre-positive}.  Set
\[
 N_{-1}=\ker(FP^3:V_1\to\mathbb Q),\qquad
 N_j=\operatorname{rad}(G_j|_{N_{j-1}})\ (j=0,1,2),\qquad K=N_2.
\]
The zero case of the index theorem gives, successively,
\begin{equation}
          G_j|_{N_{j-1}}\le0,
          \qquad G_j(N_j,V_1)=0\qquad(j=0,1,2).
 \label{b:nested-radicals}
\end{equation}
Indeed $N_{-1}=P^{\perp_{G_0}}$; after the first step use
$G_{j+1}(P,D)=G_j(L,D)$.  Notice that $F\in K$.

We also need the boundary vanishing
\begin{equation}
                        FLZ_iD=0\qquad(D\in N_1).
 \label{b:boundary-vanishing}
\end{equation}
Let $s_i=\operatorname{rank}\widehat Q_i>0$ and consider the bundle of
quotient lines $\pi:\mathbb P(\widehat Q_i)\to W$, with nef tautological
class $\xi$.  The generating sequence and the projective bundle formula
give
\[
 \pi_*\xi^{s_i-1}=1,\qquad
 \pi_*\xi^{s_i}=c_1(\widehat U_i),\qquad
 \pi_*\xi^{s_i+1}=c_2(\widehat U_i).
\]
For example $c_1(\widehat Q_i)=c_1(\widehat U_i)$ and
$c_2(\widehat Q_i)=c_1(\widehat U_i)^2-c_2(\widehat U_i)$, which fixes
the quotient-line convention in the last identity.  On this smooth
$(s_i+4)$-fold apply Lemma~\ref{b:mixed-index} with weight
$FL\xi^{s_i}$.  By \eqref{b:fibre-c1} the square of $P$ is
$t_iFLP^3>0$.  For $D\in N_1$ its pairing with $P$ and its square are
respectively $t_iFLP^2D=0$ and $t_iFLPD^2=0$, by
\eqref{b:nested-radicals}.  Therefore $D$ is in the radical of the
weighted form.  Pairing it with $\xi$ yields
$FLc_2(\widehat U_i)D=0$.  Subtracting $a_iFLP^2D=0$ proves
\eqref{b:boundary-vanishing}.

\emph{A negative block for the fibre form.}
Choose rational complements
$N_{j-1}=T_j\oplus N_j$ and rational bases of $T_j$, for $j=0,1,2$.
For sufficiently small positive rational $\epsilon$ the following list
$\mathcal A$ has negative-definite Gram matrix for $(A,B)\mapsto FAB$:
\begin{equation}
      Z_1,\ldots,Z_r,\qquad
      (P+\epsilon L)D\quad
             (D\text{ in the chosen bases of }T_0,T_1,T_2).
 \label{b:fibre-negative-list}
\end{equation}
To prove this, rescale the block from $T_j$ by $\epsilon^{-j/2}$ solely
for the matrix calculation.  Its Gram matrix tends to the orthogonal sum
of
\[
 \delta(\deg z_i z_j)_{ij},\qquad
 G_0|_{T_0},\qquad 2G_1|_{T_1},\qquad G_2|_{T_2},
\]
all negative definite.  A cross term between levels $j<k$ is
$O(\epsilon^k)$ before rescaling by
\eqref{b:nested-radicals}, and hence tends to zero afterwards.  A cross
term between $Z_i$ and level $j=0,1$ is
$O(\epsilon^{1-j/2})$ after rescaling by
\eqref{b:fibre-primitive}.  At level two it vanishes identically by
\eqref{b:boundary-vanishing}.  This proves the assertion and permits a
fixed rational choice of $\epsilon$.  The cycles themselves have not
been multiplied by irrational scalars.  The length of $\mathcal A$ is
\[
                         r+\rho(W)-1-\dim K.
\]
The same identities give
\begin{equation}
                     FALD=0\qquad(A\in\mathcal A,\ D\in K).
 \label{b:last-cross-vanishing}
\end{equation}

\emph{Completing the negative dimension on a fourfold.}
For large $m$, the line bundle $\mathcal O_C(m[c])$ is generated, so
$L+mF$ is very ample.  Bertini over $k_0$ gives smooth integral members
$Y_m$, and adjunction makes $K_{Y_m}$ very ample because $K_W+L+mF$
is very ample.  From \eqref{b:relative-serre}, the projection formula,
and the one-dimensional base,
\[
 H^i(W,K_W+n(L+mF))=0\qquad(i\ge2,\ n\ge1).
\]
Serre duality gives $H^j(W,\mathcal O_W(-nY_m))=0$ for $j\le3$ and
$n\ge1$.  Lemma~\ref{b:picard-sections} therefore shows
\begin{equation}
              \operatorname{Pic}(W)\simeq\operatorname{Pic}(Y_m),
              \qquad \rho(Y_m)\le\rho(W).
 \label{b:fivefold-picard}
\end{equation}
The inequality follows because numerical equivalence of divisors
restricts, so the induced map on numerical divisor spaces is surjective.

Restrict the classes in $\mathcal A$ to $Y_m$.  Add the classes $LD$ for
a rational basis of $K\cap\ker(L^4:V_1\to\mathbb Q)$ and the single
class
\[
                              E_m=L^2-mFL.
\]
The middle list has length $\dim K-1$, since $F\in K$ and $FL^4>0$.
Its Gram matrix on $Y_m$ is exactly $(L^3DT)$: its term involving $m$
vanishes by \eqref{b:nested-radicals}.  This matrix is negative definite
by the divisor index theorem for $L$ on the smooth fivefold $W$, because
all its vectors satisfy $L^4D=0$.  Its cross terms with $\mathcal A$ are
constant in $m$, by \eqref{b:last-cross-vanishing}.

The last class has the exact identities
\begin{align}
 (L+mF)E_mB&=L^3B
           &&\text{for every fixed codimension-two class }B\text{ on }W,
           \label{b:last-cross}\\
 (L+mF)E_m^2&=L^5-mFL^4.\label{b:last-negative}
\end{align}
They follow from $F^2=0$.  Thus the cross terms of $E_m$ with the middle
list vanish, and those with $\mathcal A$ are constant.  Rescaling
$\mathcal A$ and $E_m$ by $m^{-1/2}$ in the real Gram matrix gives the
negative-definite limit
\[
 (FAB)_{A,B\in\mathcal A}\mathbin{\perp}
       (L^3DT)_{D,T\in K\cap\ker L^4}\mathbin{\perp}(-FL^4).
\]
Consequently the actual rational cycles before rescaling span a negative
subspace of dimension
\[
 (r+\rho(W)-1-\dim K)+(\dim K-1)+1=r+\rho(W)-1
\]
on every sufficiently large smooth $Y_m$.  By
\eqref{b:inertia-identity} and \eqref{b:fivefold-picard},
\[
 \nu(Y_m)=n_-(N^2(Y_m)_{\mathbb R})-\rho(Y_m)+1
                       \ge r+\rho(W)-\rho(Y_m)\ge r.
\]
This proves the transfer.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{b:prime-closure-reduction}]
Choose actual rational cycles spanning a negative-definite subspace of
$P_h(X)$ of dimension $r=\nu(X)$, with $h$ very ample and integral.
Descend this finite marking, its generated-bundle presentations, and the
finite rational equivalences used above to a finitely generated subfield
of the given algebraically closed field.  If its transcendence degree is
$n>0$, choose a transcendence basis $t_1,\ldots,t_n$ and let $k_0$ be the
algebraic closure of $\mathbb F_p(t_1,\ldots,t_{n-1})$ inside the original
field.  The compositum with the field of definition is finite over
$k_0(t_n)$ and is the function field of a smooth projective curve over
$k_0$.  The descended marks remain primitive against every geometric divisor:
each such test can be computed after embedding an algebraic closure of
the function field into the original field.

Proposition~\ref{b:fivefold-transfer} now gives a fourfold over $k_0$ with
at least $r$ primitive negative directions and very ample canonical
bundle.  On this new fourfold choose actual rational representatives of
a negative primitive subspace, and repeat.  The transcendence degree
decreases at every step, so the process reaches
$\overline{\mathbb F}_p$.  If the initial degree is already zero, apply
the same construction to the constant family over a smooth projective
curve; this supplies the asserted section presentation and very ample
canonical bundle.  All the numerical spaces used in the argument are
geometric.
\end{proof}

\subsection{Four norm cycles over the prime field}

\begin{proof}[Proof of Theorem~\ref{b:primefield-normal-form}]
Condition (2) immediately implies (1).  Conversely, suppose (1).  By
Proposition~\ref{b:prime-closure-reduction}, there is a fourfold over
$\overline{\mathbb F}_p$ with very ample canonical class and positive
$\nu$.  Choose a negative actual rational cycle primitive for that
canonical class.  After descent of this finite data we have
\begin{equation}
 X/\mathbb F_{p^a},\qquad h=K_X\text{ very ample},\qquad
 z\in\mathrm{CH}^2(X)_{\mathbb Q},\qquad
 \deg_X(z^2)=-\beta<0,
 \label{b:finite-seed}
\end{equation}
where $z$ is primitive against every divisor on
$X_{\overline{\mathbb F}_p}$.  Write $k=\overline{\mathbb F}_p$ and form
\[
        W=\left(\operatorname{Res}_{\mathbb F_{p^a}/\mathbb F_p}X
                                                   \right)^4.
\]
Over $k$ this is a product of $M=4a$ conjugate fourfolds $X_\alpha$,
partitioned into four Galois orbits of length $a$.  The product and its
canonical very ample bundle have their natural finite Galois descent
data, so $W$ is smooth, projective, and geometrically integral over
$\mathbb F_p$.  Equivalently, the projective scheme can be obtained by
descending the embedding given by the complete canonical linear system
on the conjugate product.  Put
\[
 H=K_W,\qquad H|_{W_k}=\sum_{\alpha=1}^M p_\alpha^*h_\alpha,\qquad
 d=4M-4,\qquad A=\deg_X(h^4)>0.
\]

Apply Lemma~\ref{b:picard-sections} successively, over $\mathbb F_p$, to
cut $W$ by $d$ smooth hypersurfaces whose classes on the preceding cuts
are $b_1H,\ldots,b_dH$.  At each step the degree is chosen sufficiently
large after the previous cuts have been fixed.  The result is a smooth
projective geometrically integral fourfold $i:V\hookrightarrow W$ with
\begin{align}
 [V]&=cH^d,\qquad c=\prod_{j=1}^d b_j>0,
       \label{b:primefield-section-class}\\
 K_V&=\left(1+\sum_{j=1}^d b_j\right)H|_V,
       \label{b:primefield-canonical}\\
 \operatorname{Pic}(W_k)&\simeq\operatorname{Pic}(V_k).
       \label{b:primefield-picard}
\end{align}
In particular $K_V$ is very ample.  No condition on the fibre dimensions
of the projections is needed in this construction.

For each geometric factor put
$w_\alpha=i^*p_\alpha^*z_\alpha\in\mathrm{CH}^2(V_k)_{\mathbb Q}$.
These are actual Chow pullbacks.  We verify their primitivity against
all geometric divisors, including those not induced from individual
factors of the product.  By \eqref{b:primefield-picard}, a divisor on
$V_k$ extends to a divisor $D$ on $W_k$.  Let
$H_\alpha=p_\alpha^*h_\alpha$ and $H'=H-H_\alpha$.  The class $H'$ is
pulled back from a product of dimension $d$, and hence
$(H')^{d+1}=0$.  Every term of
\[
                   (p_\alpha)_*(D H^{d+1})
\]
therefore contains $h_\alpha$ and lies in
$h_\alpha\mathrm{CH}^1(X_\alpha)_{\mathbb Q}$.  More explicitly, the
terms with exponent one and two of $H_\alpha$ give respectively
$h_\alpha$ times a divisor and $h_\alpha^2$ times a scalar; larger
exponents push forward to zero by dimension.  Projection formula,
\eqref{b:primefield-section-class}, and
\eqref{b:primefield-canonical} prove
\begin{equation}
                       \deg_{V_k}(K_V w_\alpha D|_V)=0.
 \label{b:full-geometric-primitivity}
\end{equation}

The exact Gram matrix is
\begin{equation}
 \deg_{V_k}(w_\alpha w_\gamma)=
 \begin{cases}
 0,&\alpha\ne\gamma,\\
 -\lambda,&\alpha=\gamma,
 \end{cases}
 \qquad
 \lambda=c\,\dfrac{d!}{(4!)^{M-1}}A^{M-1}\beta>0.
 \label{b:geometric-orthogonal-gram}
\end{equation}
Indeed in the diagonal case the exponent of the marked factor in $H^d$
is zero and the exponent of every other fourfold is four.  In the mixed
case the only possible top-degree term has exponent two on each marked
factor.  It contains the factors
$\deg(h_\alpha^2z_\alpha)=\deg(h_\gamma^2z_\gamma)=0$.

For $1\le j\le4$, choose the distinguished factor $X$ in the $j$th
Weil restriction after base change to $\mathbb F_{p^a}$, and let
$f_{j,0}:V_{\mathbb F_{p^a}}\to X$ be its projection.  If
$q:V_{\mathbb F_{p^a}}\to V$ is the finite base-change map, define
\[
                     \gamma_j=q_*f_{j,0}^*z
                         \in\mathrm{CH}^2(V)_{\mathbb Q}.
\]
After base change to $k$, $\gamma_j$ is the sum of the $a$ conjugate
$w_\alpha$ in that orbit.  The four cycles are therefore geometrically
primitive and satisfy
\begin{equation}
                       \deg_V(\gamma_j\gamma_l)
                                      =-a\lambda\,\delta_{jl}.
 \label{b:norm-gram}
\end{equation}
Choose rational numbers $c_1,\ldots,c_4$ with
\[
                           \sum_{j=1}^4c_j^2=\frac1{a\lambda}.
\]
For completeness, if the right side is $r/s>0$ with positive integers
$r,s$, express the integer $rs$ as a sum of four integer squares and
divide each integer by $s$.  Lagrange's four-square theorem therefore
gives rational coefficients; no square root of an arbitrary rational
intersection number is taken.  The cycle
\[
                              u=\sum_{j=1}^4c_j\gamma_j
\]
is defined over $\mathbb F_p$ and satisfies
\eqref{b:normal-form-identities}.  Finally composition of exterior
correspondences gives
\[
                 (-u\times u)^2=-u\times u,
\]
because $\deg(u^2)=-1$.  Its action on codimension-two Chow groups is
$x\mapsto-\deg(xu)u$, which has image $\mathbb Q u$ and is
self-adjoint.  This proves the theorem.
\end{proof}

\begin{remark}[What is retained by the reduction]
\label{b:marked-boundary}
Proposition~\ref{b:fivefold-transfer} constructs actual negative cycles
and proves the inequality for primitive negative dimension by subtracting
the divisor contribution to the inertia.  In the iteration, a new
negative primitive basis is chosen on the new fourfold.  Thus
Proposition~\ref{b:prime-closure-reduction} asserts an inequality of
negative indices; it supplies no identified transport of an original
marked primitive cycle through every step.  In contrast, after the finite
seed $(X,z)$ in \eqref{b:finite-seed} has been chosen, the four norm cycles
and their exact pairing are given by the displayed Chow operations.
Consequently, applying a later amplification theorem to the output $V$
uses $\nu(V)$ and the cycle $u$ on $V$.  An identity for that amplification
cannot replace $\nu(V)$ by the negative index of the original fourfold
without an additional comparison theorem.
\end{remark}

\begin{remark}[Scope of the normal form]
\label{b:normal-form-scope}
The construction is conditional on a negative direction.  It gives
neither such a direction unconditionally nor an upper bound for a
negative index.  It uses the divisor index theorem, alterations, Picard
restriction, and finite-field Bertini; it uses no Tate theorem and no
numerical-to-homological comparison in codimension two.  All primitivity
statements above are numerical and quantify over geometric divisors.
\end{remark}

\section{Equivariant carriers and actual Chow splittings}
\label{sec:equivariant}

Throughout this section, \(k\) is an algebraically closed field of arbitrary
characteristic. All Chow groups and numerical cycle spaces have rational
coefficients. For a smooth projective fourfold \(X\), write
\[
 q_X(z,w)=\deg_X(zw),\qquad
 \nu(X,h)=n_-\bigl(P_h^2(X),q_X\bigr),
\]
\[
 P_h^2(X)=\ker\bigl(h:N^2(X)_{\mathbf Q}\longrightarrow
 N^3(X)_{\mathbf Q}\bigr).
\]
Here \(h=c_1(L)\) for an actual ample line bundle \(L\), and \(n_-\) is
the negative index after extension of scalars to \(\mathbf R\).
Numerical equivalence makes \(q_X\) nondegenerate. The divisor index
theorem makes its restriction to \(hN^1(X)_{\mathbf Q}\) nondegenerate,
so that
\begin{equation}
 N^2(X)_{\mathbf Q}
 =hN^1(X)_{\mathbf Q}\mathbin{\perp}P_h^2(X).
 \label{eq:source-primitive-decomposition}
\end{equation}
In particular, numerical primitivity means vanishing against
\emph{every} divisor: \(z\in P_h^2(X)\) if and only if
\(\deg_X(zhD)=0\) for all \(D\in N^1(X)_{\mathbf Q}\).
Only the classical index theorem for divisors is used here
\cite[Chapter~19]{Fulton}.

\subsection{An equivariant complete intersection with finite projections}

Fix a positive integer \(n=2m\) divisible by four, and put
\[
 M=X^n,\quad d=4n,\quad s=4n-4,\quad
 \mathcal L=\boxtimes_{a=1}^nL,\quad
 H_M=c_1(\mathcal L)=\sum_{a=1}^n r_a^*h,\quad
 v=\deg_X(h^4).
\]
The maps \(r_a:M\to X\) are the projections. Let
\(\sigma=(12)(34)\cdots(n-1,n)\) act on \(M\).
The line bundle \(\mathcal L\) has the canonical linearization obtained
by permuting its tensor factors. Its fixed scheme is
\[
 F=\operatorname{Fix}(\sigma)\simeq X^m,\qquad \dim F=2n.
\]
This is the scheme defined by the pair diagonals, including in
characteristic two.

\begin{theorem}[Geometric carrier]\label{thm:carrier-existence}
For every sufficiently large even integer \(b\), there are
\(s\) invariant sections of \(\mathcal L^b\) whose common zero scheme
\(i:Y\hookrightarrow M\) has the following properties.
\begin{enumerate}
\item
\(Y\) is a smooth projective integral fourfold. All initial partial
intersections are smooth of the expected dimension, and \(Y\cap F\)
is empty.
\item
Restriction induces isomorphisms
\[
 \operatorname{Pic}(M)\xrightarrow{\sim}\operatorname{Pic}(Y),
 \qquad
 N^1(M)_{\mathbf Q}\xrightarrow{\sim}N^1(Y)_{\mathbf Q}.
\]
\item
Each \(p_a=r_a|_Y:Y\to X\) is finite flat, surjective, and generically
\'etale. Its degree is
\begin{equation}
 e=\frac{b^s s!}{(4!)^{n-1}}v^{n-1}>0.
 \label{eq:carrier-degree}
\end{equation}
\item
The quotient \(S=Y/\langle\sigma\rangle\) is a smooth projective
fourfold, and \(\pi:Y\to S\) is finite \'etale of degree two.
The actual ample line bundle \(i^*\mathcal L\) is the pullback of an
ample line bundle on \(S\).
\end{enumerate}
Moreover,
\begin{equation}
 i_*[Y]=b^sH_M^s\quad\text{in }\operatorname{CH}^s(M)_{\mathbf Q}.
 \label{eq:carrier-class}
\end{equation}
All assertions hold in characteristic two.
\end{theorem}

We give the construction, including the relative finiteness argument.
This last condition does not follow from smooth Bertini alone.

\begin{lemma}[Invariant jets and uniform restriction rank]
\label{lem:invariant-jets}
For every sufficiently large even \(b\), set
\(V_b=H^0(M,\mathcal L^b)^\sigma\). Then:
\begin{enumerate}
\item
At every \(x\notin F\), \(V_b\) generates the full first-jet space of
\(\mathcal L^b\) at \(x\).
\item
In an invariant local frame at \(x\in F\), its first-jet image is
\(k\oplus(T_x^*M)^\sigma\), of dimension \(1+2n\).
\item
For every algebraically closed extension \(K/k\) and every
positive-dimensional integral subvariety \(C\subset M_K\), the
restriction of \(V_b\otimes_k K\) to \(C\) has rank at least five.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose \(a>0\) such that \(\mathcal L^a\) is very ample.
At a free point \(x\), a hyperplane section of this bundle can vanish
at \(\sigma x\) and be nonzero at \(x\). Its square vanishes to order at
least two at \(\sigma x\). Multiplication by this square and by a
section of \(\mathcal L^{b-3a}\) nonzero at \(x\) carries the
first jets of \(\mathcal L^a\) isomorphically onto the full first-jet
space at \(x\), while giving zero first jet at \(\sigma x\).
The latter power is globally generated for all sufficiently large
\(b\). The trace \(u+\sigma u\) therefore has any prescribed first
jet at \(x\). This uses no division by two.

At a fixed point choose the same local frame for the two factors of
each pair. The resulting frame of \(\mathcal L^b\) is invariant.
On each pair of tangent summands the involution interchanges two
four-dimensional spaces. In characteristic different from two,
averaging arbitrary first jets gives exactly the invariant jets.
In characteristic two, traces have value zero, and their differential
image is
\(\operatorname{im}(1+\sigma)=(T_x^*M)^\sigma\).
Choose \(u\in H^0(M,\mathcal L^{b/2})\) nonzero at \(x\).
The invariant norm \(u\,\sigma u\) has nonzero value there.
Its invariant differential can be adjusted by traces.
This proves the second assertion in every characteristic.

For the last assertion work over \(K\). Choose five points of \(C\)
with pairwise disjoint \(\sigma\)-orbits. For each selected orbit,
products of at most eight hyperplanes in \(\mathcal L^a\) give a
section vanishing at all the other selected orbits and nonzero
at both points of the selected orbit, or at its single point
if that orbit is fixed. A section of the remaining power,
globally generated for sufficiently large \(b/2\), can be chosen
nonzero on the selected orbit. Thus one obtains
\(u_j\in H^0(M_K,\mathcal L^{b/2})\) such that the norms
\(u_j\sigma u_j\), for \(1\leq j\leq5\), have a diagonal evaluation
matrix with nonzero diagonal at the five selected points.
Their restrictions are linearly independent.
Formation of the invariant subspace commutes with extension of the
ground field, since it is the kernel of the linear map
\(\sigma-1\). This proves the claimed uniform statement.
\end{proof}

\begin{lemma}[Avoiding all fibre components]\label{lem:relative-avoidance}
Let \(T\to B\) be a projective morphism of schemes of finite type over
an algebraically closed field, with \(\dim B\leq q\). Let \(A\) be a
line bundle on \(T\), and \(V\subset H^0(T,A)\) a finite-dimensional
space. Suppose that on every positive-dimensional reduced
irreducible component of every geometric fibre, the restriction
of \(V\) has rank at least \(q+1\). There is a nonempty open subset
of \(V\) consisting of sections that vanish identically on none of
these components.
\end{lemma}

\begin{proof}
We first parameterize the relevant components by finitely many
families of dimension at most \(q\). Over a generic point of a
reduced irreducible component of \(B\), the finitely many reduced
geometric components of the fibre are defined over a finite
extension of its function field. Normalize an affine open of
that component of \(B\) in such an extension, allowing a purely
inseparable extension when necessary. Take the closures of the
generic components after this finite base change. After shrinking
the base, generic flatness and the openness of geometric integrality
give flat families with geometrically integral fibres. Their union
covers the fibres, and their pairwise intersections contain no
component, after a further shrinking. These assertions follow by
spreading the corresponding generic-fibre statements; the
irreducible-component and shrinking results are recalled in
\cite[Tags 054V and 0553]{StacksProject}.
Noetherian induction on the complement gives finitely many such
families, over finite covers of locally closed strata of \(B\).
Each parameter scheme still has dimension at most \(q\).

In each family, refine the parameter stratification so that the
pushforward of the restricted line bundle commutes with base
change and the evaluation map from \(V\) has constant rank.
This is the cohomology and base-change stratification for a
projective family: the finite-complex description
\cite[Tag 07VJ]{StacksProject}, followed by stratification by
the ranks of its differentials, supplies such strata.
The condition that a section vanish
identically on a fibre is then the kernel of this evaluation map.
Its fibre has codimension at least \(q+1\) in \(V\).
Consequently the incidence of a parameter and a vanishing section
has dimension at most
\(\dim V-(q+1)+q=\dim V-1\).
The closure of its image in \(V\) is proper.
There are only finitely many families and strata, so the complement
of the union of these proper closed subsets is the required open.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:carrier-existence}]
Choose \(b\) sufficiently large and even for
Lemma~\ref{lem:invariant-jets}. The ordered tuples of sections
are parameterized by the irreducible affine space \(V_b^s\).
We describe nonempty open conditions on this space.

\emph{Smooth flags and the fixed scheme.}
For the first \(r\) sections and a free point \(x\), the condition
that they vanish and have differential rank less than \(r\) has
codimension
\[
 r+(d-r+1)=d+1
\]
in the tuple space. The possible point has dimension \(d\), so
the closure of the bad incidence has proper image.
At a fixed point, for \(r\leq2n\) the corresponding codimension is
\[
 r+(2n-r+1)=2n+1>\dim F.
\]
For \(r>2n\), the common-zero condition on \(F\) alone has
codimension \(r>\dim F\). These calculations use the actual jet
images in Lemma~\ref{lem:invariant-jets}. Intersecting their
complements for \(1\leq r\leq s\) gives a nonempty open on which
all initial intersections are smooth of their expected dimension.
They are nonempty: the intersection of the corresponding ample
divisor classes has positive intersection with \(H_M^{d-r}\).
Since \(s=4n-4>2n\), the last intersection misses the entire
fixed scheme.

\emph{Connectedness and Picard restriction.}
Increase \(b\), independently of the sections, so that
\begin{equation}
 H^j(M,\mathcal L^{-tb})=0
 \quad(t\geq1,\quad 0\leq j<d).
 \label{eq:ambient-negative-vanishing}
\end{equation}
Serre duality and Serre vanishing applied to
\(\omega_M\otimes\mathcal L^{tb}\) give this uniformly for \(tb\geq b\).
If \(Y_r\) is a smooth partial intersection, its Koszul resolution
then gives
\[
 H^j(Y_r,\mathcal L^{-tb}|_{Y_r})=0
 \quad(t\geq1,\quad j<d-r).
\]
The untwisted resolution also gives
\(H^0(Y_r,\mathcal O_{Y_r})=k\). Thus the smooth \(Y_r\) is
connected and hence integral. For the ample divisor
\(Y_r\subset Y_{r-1}\), the displayed vanishing supplies
\(H^1\) and \(H^2\) of every positive negative-normal twist on
\(Y_r\). The ambient variety is regular, also away from that
divisor. The hypotheses of the Grothendieck--Lefschetz theorem
for Picard groups are therefore satisfied
\cite[Exp.~XII, Cor.~3.6]{SGA2}. It follows at every step that
\(\operatorname{Pic}(Y_{r-1})\to\operatorname{Pic}(Y_r)\) is
an isomorphism.

Restriction on numerical divisor spaces is consequently
surjective. If \(\alpha\in N^1(M)_{\mathbf Q}\) restricts to zero,
then for every divisor \(\gamma\) on \(M\),
\[
 0=\deg_Y(i^*\alpha\,i^*\gamma\,H^2)
   =b^s\deg_M(\alpha\gamma H_M^{d-2}),
 \qquad H=i^*H_M.
\]
Nondegeneracy of the divisor index form on \(M\) gives
\(\alpha=0\). This proves injectivity as well.

\emph{Finiteness of all projections.}
For every \(a\), the morphism \(M\to X\) is flat with
Cohen--Macaulay fibres of pure dimension \(s\).
Apply Lemma~\ref{lem:relative-avoidance}, with \(q=4\), to all
these finitely many morphisms, using the image of \(V_b\) on
the scheme being cut. The uniform rank assertion in
Lemma~\ref{lem:invariant-jets} shows that a general invariant
section contains no component of any geometric fibre.
It is therefore a nonzerodivisor on each fibre. The relative
effective-Cartier-divisor criterion
\cite[Tag 062Y]{StacksProject} preserves flatness, and
the resulting fibres are Cohen--Macaulay of pure dimension
\(s-1\). They remain nonempty: a section of an ample line
bundle cannot be nowhere vanishing on a positive-dimensional
proper component.

Repeat this argument on the successive intersections,
simultaneously for all the projections. The rank bound applies
to every positive-dimensional integral subvariety of \(M\), so
the same \(V_b\) works at each step. After \(s\) cuts all fibres
are nonempty and zero-dimensional. This constructs at least
one tuple for which all projections are finite and flat.
For the universal intersection in \(M\times V_b^s\), the locus
in \(X\times V_b^s\) of fibres of dimension at least one is
closed by properness and upper semicontinuity
\cite[Tag 0D4I]{StacksProject}. Its projection
to \(V_b^s\) is closed because \(X\) is proper.
Thus simultaneous finiteness is a nonempty open condition.
Intersect it with the open already constructed for smoothness.
The resulting finite maps are flat by miracle flatness
\cite[Tag 00R4]{StacksProject}.
The complete-intersection class gives
\[
 (p_a)_*[Y]
 =b^s(r_a)_*H_M^s
 =\frac{b^s s!}{(4!)^{n-1}}v^{n-1}[X].
\]
This proves the degree formula and surjectivity.

\emph{Generic separability.}
Consider the incidence of a free point \(x\in M\setminus F\)
and a tuple of sections vanishing there. It is a vector bundle
over \(M\setminus F\), hence irreducible, and dominates \(V_b^s\):
a general smooth fourfold constructed above is nonempty and
misses \(F\). At one free point choose a four-dimensional
subspace of \(T_xM\) whose projections to the tangent spaces of
all factors are isomorphisms. The full first-jet assertion
realizes its annihilator as the differentials of the \(s\)
sections. The condition that all restricted projection
differentials be isomorphisms is consequently a nonempty open
of this incidence. Its image contains a nonempty open of the
tuple space by constructibility and dominance.
Intersecting again, every \(p_a\) is \'etale at a point and hence
generically \'etale on the integral \(Y\).

\emph{The quotient.}
The constant group scheme \(C_2\) is finite \'etale also when
\(\operatorname{char}(k)=2\). Absence of the fixed scheme gives
a free action. The free finite-group quotient theorem
\cite[Tag 07S7]{StacksProject} gives a scheme quotient and
an fppf \(C_2\)-torsor \(Y\to S\); it is finite \'etale of
degree two. Smoothness and properness descend. The canonical
linearization of \(i^*\mathcal L\) descends this actual line
bundle to \(S\), and ampleness descends under a finite
surjective map. Hence \(S\) is projective.
Finally, the regular complete intersection has the class
in \eqref{eq:carrier-class}.
\end{proof}

\subsection{An explicit Chow projector on the original fourfold}

For smooth projective fourfolds \(U,V\), a correspondence from
\(U\) to \(V\) means an element of
\(\operatorname{CH}^4(U\times V)_{\mathbf Q}\), acting by
\[
 \Gamma_*z=(\operatorname{pr}_V)_*
             (\Gamma\cdot\operatorname{pr}_U^*z).
\]
Composition is the usual intersection-and-pushforward operation;
transpose exchanges the factors \cite[Tag 0FFZ]{StacksProject}.
All identities of correspondences below are identities modulo
rational equivalence, before passing to numerical equivalence.

Choose rational divisor classes
\(D_0=h,D_1,\ldots,D_{\rho-1}\) representing a basis of
\(N^1(X)_{\mathbf Q}\), and set
\[
 C_\alpha=hD_\alpha,\qquad
 A_{\alpha\beta}=\deg_X(C_\alpha C_\beta).
\]
The divisor index theorem says that \(A\) is nonsingular, with
signature \((1,\rho-1)\). Define
\begin{align}
 L_X&=\sum_{\alpha,\beta}(A^{-1})_{\alpha\beta}
                  C_\alpha\times C_\beta,\qquad
 T_r=\frac{1}{v}h^{4-r}\times h^r\quad(r=0,1,3,4),\notag\\
 \widehat P_X&=\Delta_X-L_X-\sum_{r=0,1,3,4}T_r.
 \label{eq:explicit-source-projector}
\end{align}

\begin{lemma}\label{lem:source-projector}
The correspondence \(\widehat P_X\) is a self-dual Chow
idempotent. It satisfies
\begin{equation}
 (\widehat P_X)_*h^r=0\ (0\leq r\leq4),\qquad
 (\widehat P_X)_*C_\alpha=0,\qquad
 (\widehat P_X)_*N^2(X)_{\mathbf Q}=P_h^2(X).
 \label{eq:source-projector-actions}
\end{equation}
If \(Z\in\operatorname{CH}^2(X)_{\mathbf Q}\) has numerically
primitive class, then
\begin{equation}
 (\widehat P_X)_*Z=Z
 \quad\text{in }\operatorname{CH}^2(X)_{\mathbf Q}.
 \label{eq:source-cycle-unchanged}
\end{equation}
\end{lemma}

\begin{proof}
Composition of decomposable correspondences contracts their
middle factors by the intersection degree when their codimensions
sum to four, and gives zero otherwise. Thus \(L_X^2=L_X\);
it is self-dual since \(A^{-1}\) is symmetric. The four \(T_r\)
are mutually orthogonal idempotents, orthogonal to \(L_X\), and
\(T_r^t=T_{4-r}\). Their sum and \(L_X\) are therefore
orthogonal self-dual idempotents, proving the first assertion.
The \(T_r\) project onto the corresponding powers of \(h\),
while \(L_X\) fixes \(h^2=C_0\) and every \(C_\alpha\).
Their subtraction from the diagonal proves the first two
identities in \eqref{eq:source-projector-actions}.
On codimension-two classes the \(T_r\) act by zero, while
\(L_X\) is precisely the orthogonal projection onto
\(hN^1(X)_{\mathbf Q}\). This proves the remaining numerical
identity. Finally,
\[
 (L_X)_*Z
 =\sum_{\alpha,\beta}(A^{-1})_{\alpha\beta}
              \deg_X(ZC_\alpha)\,C_\beta=0
\]
as an actual Chow class when \(Z\) is numerically primitive.
Equation \eqref{eq:source-cycle-unchanged} follows.
\end{proof}

\begin{remark}\label{rem:not-degree-pure}
The idempotent \(\widehat P_X\) is not asserted to be a
cohomological degree-four Chow--K\"unneth projector. In general
it retains components in other cohomological degrees.
Its asserted primitive action is exactly its action on
numerical codimension-two classes. This distinction is necessary
both in the motivic splitting below and in comparing it with
standard conjectures.
\end{remark}

\subsection{Chow trace identities and the complete divisor test}

Fix a carrier \(Y\) from Theorem~\ref{thm:carrier-existence},
write \(H=i^*H_M\), and let
\(P_a\in\operatorname{CH}^4(X\times Y)_{\mathbf Q}\) be the
transpose graph of \(p_a:Y\to X\). Thus
\((P_a)_*=p_a^*\) and \((P_a^t)_*=p_{a*}\).
The graph composition formula and \eqref{eq:carrier-class} give
\begin{align}
 P_a^tP_a&=e\Delta_X, \label{eq:equal-projection-trace}\\
 P_a^tP_c&=R\quad(a\ne c), \label{eq:cross-projection-trace}\\
 R&=\frac{b^s s!\,v^{n-2}}{(4!)^{n-2}}
       \sum_{r=0}^4\frac{h^r\times h^{4-r}}{r!(4-r)!}.
 \label{eq:cross-projection-polynomial}
\end{align}
Indeed the first composition is the pushforward of \(Y\)
along \((p_a,p_a)\), and the second is its pushforward along
\((p_c,p_a)\). In the multinomial expansion of \(H_M^s\),
every omitted factor has exponent four; the two retained
exponents sum to four. This proves the formulas in Chow,
without a cycle-class injectivity assertion. In particular,
\begin{equation}
 \widehat P_XR=R\widehat P_X=0.
 \label{eq:cross-trace-annihilation}
\end{equation}
The extra four \(T_r\) in \eqref{eq:explicit-source-projector}
are what make this an identity in the entire correspondence
ring, rather than only an identity on \(N^2(X)\).

For \(1\leq j\leq m\), define
\begin{align}
 \Phi_j&=(P_{2j-1}-P_{2j})\widehat P_X,\qquad
 e_-=\tfrac12(\Delta_Y-\Gamma_\sigma),\notag\\
 \Psi_j&=\frac{1}{2e}\Phi_j^t,\qquad
 E_j=\frac{1}{2e}\Phi_j\Phi_j^t.
 \label{eq:transfer-correspondences}
\end{align}
The coefficient \(1/2\) is a rational coefficient of a cycle,
and is legitimate also in characteristic two.
The involution exchanges the two projections in each pair, so
\begin{equation}
 e_-\Phi_j=\Phi_j,\qquad
 \Phi_i^t\Phi_j=2e\,\delta_{ij}\widehat P_X.
 \label{eq:exact-chow-trace}
\end{equation}
For equal indices the latter formula follows from
\(\widehat P_X(2e\Delta_X-2R)\widehat P_X\).
For distinct indices the four cross terms in
\eqref{eq:cross-projection-trace} cancel.
Consequently
\begin{equation}
 E_iE_j=\delta_{ij}E_j,\quad E_j^t=E_j,\quad
 e_-E_j=E_je_-=E_j,\quad
 \Psi_i\Phi_j=\delta_{ij}\widehat P_X.
 \label{eq:orthogonal-chow-retracts}
\end{equation}

To place these summands in the full primitive anti-invariant
space, it remains to test all divisors of \(Y\), including
mixed divisor classes on \(X^n\). We do so in Chow.
Put
\[
 o=\frac{h^4}{v}\in\operatorname{CH}^4(X)_{\mathbf Q},
 \qquad \deg(o)=1.
\]
For \(D\in\operatorname{CH}^1(M)_{\mathbf Q}\), define
\begin{equation}
 s_a(D)=(r_a)_*\left(D\prod_{c\ne a}r_c^*o\right),\qquad
 D^{\mathrm{mix}}=D-\sum_{a=1}^n r_a^*s_a(D).
 \label{eq:weighted-axis-normalization}
\end{equation}
The first expression is in \(\operatorname{CH}^1(X)_{\mathbf Q}\).
For an external divisor,
\(s_a(r_c^*D')=\delta_{ac}D'\): when \(a\ne c\), the product
\(oD'\) has codimension five on a fourfold.
It follows that
\begin{equation}
 s_a(D^{\mathrm{mix}})=0
 \quad\text{in }\operatorname{CH}^1(X)_{\mathbf Q}
 \quad\text{for every }a.
 \label{eq:normalized-axis-zero}
\end{equation}

\begin{lemma}[Exact mixed-divisor vanishing]\label{lem:mixed-chow-zero}
With this normalization,
\begin{equation}
 p_{a*}\bigl(H\,i^*D^{\mathrm{mix}}\bigr)=0
       \quad\text{in }\operatorname{CH}^2(X)_{\mathbf Q}.
 \label{eq:mixed-chow-zero}
\end{equation}
For each of the chosen divisors \(D_\alpha\),
\begin{equation}
 p_{a*}(Hp_c^*D_\alpha)=
 \begin{cases}
  (s+1)e\,hD_\alpha,&a=c,\\[2pt]
  \displaystyle\frac{2(s+1)e}{v}
              \deg_X(h^3D_\alpha)\,h^2,&a\ne c.
 \end{cases}
 \label{eq:external-divisor-pushforward}
\end{equation}
\end{lemma}

\begin{proof}
The left side of \eqref{eq:mixed-chow-zero} equals
\(b^s(r_a)_*(H_M^{s+1}D^{\mathrm{mix}})\).
Expand \(H_M^{s+1}\), and let \(t_a\) be the exponent of
\(r_a^*h\) in a term. Terms having an exponent greater than
four vanish.
There is no surviving term with \(t_a=0\), since the other
exponents would sum to \(4n-3>4(n-1)\).
For \(t_a=1\), all other exponents are four, and the
pushforward is a multiple of \(h\,s_a(D^{\mathrm{mix}})\).
For \(t_a=2\), one other exponent, say \(t_c\), is three,
and all the others are four. Before multiplication by \(h^2\)
the pushforward has codimension zero on \(X\), so it is a
scalar multiple of \([X]\). Pairing it with \(h^4\)
computes that scalar, up to a nonzero constant, as
\(\deg_X(h^3s_c(D^{\mathrm{mix}}))\), which is zero.
For \(t_a\geq3\), the same intermediate pushforward has
codimension \(2-t_a<0\), and hence vanishes.
This proves \eqref{eq:mixed-chow-zero} by
\eqref{eq:normalized-axis-zero}. Expansion with an external
divisor has just one surviving term: its exponents are
\((1,4,\ldots,4)\) when \(a=c\), and two, three, and
four on the retained factor, the divisor factor, and all
other factors when \(a\ne c\). The multinomial coefficients
give \eqref{eq:external-divisor-pushforward}.
\end{proof}

Every divisor class of \(Y\) lifts to \(M\). For a lift \(D\),
decompose it as in \eqref{eq:weighted-axis-normalization}
and replace each \(s_a(D)\), modulo numerical equivalence,
by a rational linear combination of the \(D_\alpha\).
The discarded external divisor is numerically trivial on
\(X\), and its pullback to \(Y\) is numerically trivial by
the projection formula. Therefore \(N^1(Y)_{\mathbf Q}\)
has representatives that are restrictions of sums of
the external \(r_a^*D_\alpha\) and normalized
\(D^{\mathrm{mix}}\).

This space of representatives is stable under \(\sigma\),
because the same \(o\) is used on all factors. Choose a
numerical eigenbasis, lift it in this space, and apply
\((1\pm\sigma^*)/2\) to the representatives.
We obtain a full numerical basis represented by actual
rational Chow divisors \(B_\lambda^+,B_\mu^-\), with
\(\sigma^*B_\lambda^+=B_\lambda^+\) and
\(\sigma^*B_\mu^-=-B_\mu^-\) in Chow. For either sign, put
\(U_\alpha=HB_\alpha\). The preceding lemma and
\eqref{eq:source-projector-actions} imply
\begin{equation}
 (\Phi_j^t)_*U_\alpha=0
       \quad\text{in }\operatorname{CH}^2(X)_{\mathbf Q}.
 \label{eq:complete-chow-divisor-test}
\end{equation}
This proves full numerical primitivity and the stronger
Chow vanishing needed for composition of projectors.

\begin{theorem}[Actual primitive anti-invariant splitting]
\label{thm:chow-amplification}
There is a self-dual idempotent
\(\Pi_Y^-\in\operatorname{CH}^4(Y\times Y)_{\mathbf Q}\)
whose image on \(N^2(Y)_{\mathbf Q}\) is exactly
\[
 P_H^2(Y)^-=P_H^2(Y)\cap N^2(Y)_{\mathbf Q}^-.
\]
For the correspondences in \eqref{eq:transfer-correspondences},
one has the actual Chow identities
\begin{equation}
 \Pi_Y^-\Phi_j=\Phi_j,\qquad
 \Phi_j^t\Pi_Y^-=\Phi_j^t,\qquad
 \Pi_Y^-E_j=E_j\Pi_Y^-=E_j.
 \label{eq:primitive-chow-containment}
\end{equation}
In the rational Chow-correspondence category there is a split
decomposition
\begin{equation}
 (Y,\Pi_Y^-,0)\simeq
 \bigoplus_{j=1}^m(X,\widehat P_X,0)
 \ \oplus\
 \left(Y,\Pi_Y^--\sum_{j=1}^m E_j,0\right).
 \label{eq:actual-chow-splitting}
\end{equation}
If \(Z,W\in\operatorname{CH}^2(X)_{\mathbf Q}\) have
numerically primitive classes, then
\begin{align}
 (\Phi_j)_*Z&=p_{2j-1}^*Z-p_{2j}^*Z
       &&\text{in }\operatorname{CH}^2(Y)_{\mathbf Q},
       \label{eq:actual-original-cycle-transfer}\\
 \deg_Y\bigl((\Phi_i)_*Z\,(\Phi_j)_*W\bigr)
       &=2e\,\delta_{ij}\deg_X(ZW).
       \label{eq:actual-original-gram}
\end{align}
\end{theorem}

\begin{proof}
Write \(U_\mu^-=HB_\mu^-\) and
\(G_{\mu\nu}^-=\deg_Y(U_\mu^-U_\nu^-)\).
The number \(\deg_Y(H^3B_\mu^-)\) is its own negative
under \(\sigma\), so it is zero. The divisor index theorem
therefore makes \(G^-\) negative definite. Define
\[
 L_Y^-=\sum_{\mu,\nu}((G^-)^{-1})_{\mu\nu}
                    U_\mu^-\times U_\nu^-,
 \qquad
 \Pi_Y^-=e_--L_Y^-,
\]
using zero for the sum if the minus divisor space is zero.
Contraction of middle factors gives
\((L_Y^-)^2=L_Y^-=(L_Y^-)^t\).
Since the \(U_\mu^-\) are anti-invariant in Chow,
\(e_-L_Y^-=L_Y^-e_-=L_Y^-\).
Thus \(\Pi_Y^-\) is a self-dual idempotent.

On numerical classes, \(e_-\) projects onto the minus
eigenspace, while \(L_Y^-\) projects orthogonally onto
\(HN^1(Y)_{\mathbf Q}^-\). The plus and minus eigenspaces
are orthogonal, so being orthogonal to this entire minus
divisor block is equivalent, inside the minus eigenspace,
to being orthogonal to all of \(HN^1(Y)_{\mathbf Q}\).
The numerical image is therefore exactly \(P_H^2(Y)^-\).
This checks all divisor tests, with no assumption that
divisors on \(X^n\) are sums of external divisors.

By \eqref{eq:complete-chow-divisor-test}, composition of
\(L_Y^-\) with \(\Phi_j\) is zero as a Chow correspondence;
transpose gives the analogous identity on the other side.
Together with \eqref{eq:orthogonal-chow-retracts}, this proves
\eqref{eq:primitive-chow-containment} and the split
decomposition \eqref{eq:actual-chow-splitting}.
The maps on its \(j\)-th source summand are explicitly
\(\Phi_j\) and \(\Psi_j=(2e)^{-1}\Phi_j^t\).
This is the elementary idempotent interpretation of Chow
motives \cite[Tag 0FG9]{StacksProject}; no degree-pure
primitive motive is being assumed.

Equation \eqref{eq:actual-original-cycle-transfer} follows
from \eqref{eq:source-cycle-unchanged}.
Finally, adjointness of transpose under the intersection
pairing and \eqref{eq:exact-chow-trace} give
\[
 q_Y((\Phi_i)_*Z,(\Phi_j)_*W)
 =q_X\bigl(Z,(\Phi_i^t\Phi_j)_*W\bigr)
 =2e\,\delta_{ij}q_X(Z,W),
\]
as asserted.
\end{proof}

\subsection{The residual form and its exact negative index}

\begin{theorem}[Residual decomposition]\label{thm:residual-splitting}
For a carrier with \(n=2m\), define
\begin{equation}
 Q_n=\Pi_Y^--\sum_{j=1}^m E_j,\qquad
 R_n=(Q_n)_*N^2(Y)_{\mathbf Q},\qquad
 r_n=n_-(R_n,q_Y).
 \label{eq:actual-residual-projector}
\end{equation}
Then \(Q_n\) is a self-dual Chow idempotent, the restriction
of \(q_Y\) to \(R_n\) is nondegenerate, and
\begin{equation}
 (P_H^2(Y)^-,q_Y)
 \simeq
 \mathop{\perp}_{j=1}^{n/2}(P_h^2(X),\,2e\,q_X)
 \ \mathbin{\perp}\ (R_n,q_Y).
 \label{eq:fourfold-residual-isometry}
\end{equation}
Consequently,
\begin{equation}
 n_-\bigl(P_H^2(Y)^-,q_Y\bigr)
 =\frac n2\,\nu(X,h)+r_n,\qquad
 r_n\in\mathbf Z_{\geq0}.
 \label{eq:fourfold-exact-inertia}
\end{equation}
\end{theorem}

\begin{proof}
The identities
\(E_iE_j=\delta_{ij}E_j\) and
\(\Pi_Y^-E_j=E_j\Pi_Y^-=E_j\) imply directly that
\[
 Q_n^2=Q_n,\quad Q_n^t=Q_n,\quad
 Q_nE_j=E_jQ_n=0,\quad \Pi_Y^-Q_n=Q_n.
\]
A self-dual correspondence is self-adjoint for the numerical
intersection form. A self-adjoint idempotent on a
nondegenerate space has orthogonal image and kernel, and
the form restricted to either is nondegenerate.
The numerical images of \(Q_n,E_1,\ldots,E_m\) therefore
give an orthogonal direct-sum decomposition of the numerical
image of \(\Pi_Y^-\).

The image of \(E_j\) is exactly
\((\Phi_j)_*P_h^2(X)\).
Indeed \(\Phi_j=\Phi_j\widehat P_X\),
\(E_j=(2e)^{-1}\Phi_j\Phi_j^t\), and
\(\Phi_j^t\Phi_j=2e\widehat P_X\).
The last equation also makes \((2e)^{-1}\Phi_j^t\)
a left inverse on that source primitive space.
Equation \eqref{eq:actual-original-gram} identifies the
restricted form with \(2e q_X\), proving
\eqref{eq:fourfold-residual-isometry}.
Negative index is additive under orthogonal sums and
unchanged by the positive scalar \(2e\). This proves
\eqref{eq:fourfold-exact-inertia}.
\end{proof}

Thus the entire original primitive form, with prescribed
actual cycle representatives, survives in \(n/2\)
orthogonal copies. The residual term is defined by an
explicit algebraic projector. Its negative index is
nonnegative by definition; no sign assertion about its
quadratic form, and no bound on \(r_n\), has been obtained.
The isometry \eqref{eq:fourfold-residual-isometry} is an
isometry at the numerical fourfold stage. Subsequent
restriction to a generic fibre involves a vertical
correction and is treated separately.

\begin{proposition}[A forced negative class outside the primitive space]
\label{prop:minus-divisor-boundary}
For the actual divisor
\(\delta=p_1^*h-p_2^*h\) on a carrier, one has
\begin{equation}
 \deg_Y(H^2\delta^2)
 =-\frac{(s+1)(s+2)}{3}\,e\,v<0.
 \label{eq:negative-nonprimitive-divisor}
\end{equation}
The class \(H\delta\) is anti-invariant and nonzero, but is
not primitive. In particular, positivity of the entire
minus eigenspace is not a possible receiving statement
for these carriers.
\end{proposition}

\begin{proof}
Use \eqref{eq:carrier-class} to compute intersections on
\(M\). The terms
\(\deg_Y(H^2(p_1^*h)^2)\) and
\(\deg_Y(H^2(p_2^*h)^2)\) each equal
\((s+1)(s+2)ev/2\); the mixed term
\(\deg_Y(H^2p_1^*h\,p_2^*h)\) equals
\(2(s+1)(s+2)ev/3\).
Subtracting twice the latter proves the formula.
If \(H\delta\) were primitive, testing against the divisor
\(\delta\) would make this nonzero number vanish.
\end{proof}

\begin{proposition}[Ordinary trace over the quotient annihilates the minus part]
\label{prop:quotient-trace-boundary}
Let \(\rho:T\to S\) be a morphism from a smooth projective
fourfold to the quotient of a carrier. The correspondence
\[
 C=[Y\times_S T]\in\operatorname{CH}^4(Y\times T)_{\mathbf Q}
\]
satisfies \(Ce_-=0\), and hence \(C\Phi_j=0\) for every \(j\).
\end{proposition}

\begin{proof}
The fibre product is finite \'etale over \(T\), so is a
smooth projective fourfold, possibly disconnected. Its
cycle in \(Y\times T\) is invariant under \(\sigma\) on
the \(Y\)-factor. Consequently \(C\Gamma_\sigma=C\)
as a Chow correspondence. The two claimed identities
follow from the definition of \(e_-\) and
\(e_-\Phi_j=\Phi_j\).
\end{proof}

\section{The full admissible generic Chow pairing}
\label{sec:generic-pairing}

The amplification constructed above takes place on smooth fourfolds.  We now
identify its negative index with the index of an intersection pairing on an
actual generic threefold.  The domain of this pairing is the full kernel of
the geometric cycle-class map on the arithmetic generic Chow group.  In
particular, it is not a subspace chosen to contain only the cycles coming from
the original fourfold.

Throughout this section, $k$ is algebraically closed of characteristic
$p>0$, $\ell\ne p$, and Chow and numerical groups have rational
coefficients.  For a smooth projective fourfold $M$, write
\[
 q_M(z,w)=\deg_M(zw),\qquad \nu(M,a)=n_-(P_a^2(M),q_M),
\]
\[
 P_a^2(M)=\{z\in N^2(M)_{\mathbb Q}:q_M(z,aD)=0
                        \text{ for all }D\in N^1(M)_{\mathbb Q}\},
\]
where $a$ is ample and negative indices are taken after extension from
$\mathbb Q$ to $\mathbb R$.  No ordering of an $\ell$-adic field is used.

The divisor-Tate input used below is precisely \textnormal{(Tdiv)}: for a
finitely generated field $K_0/\mathbb F_p$ and a smooth proper
$K_0$-variety $Z_0$, the map
\[
 \operatorname{Pic}(Z_0)\otimes\mathbb Q_\ell
 \longrightarrow H^2(Z_{0,\overline K_0},\mathbb Q_\ell(1))^{G_{K_0}}
\]
is surjective.  We mark its uses explicitly.  In particular, it is not an
assumption equating numerical and homological equivalence for all
codimension-two cycles on a fourfold.

\subsection{Nodal pencils and their actual total spaces}

Let $M$ be a smooth projective integral fourfold, and let $L$ be a very
ample line bundle with $\lambda=c_1(L)=t a$, $t>0$.  We use a pencil in
$|L|$ with the following properties: its base $B$ is a smooth connected
surface; its members are integral; the generic member is smooth; and each
singular member has finitely many ordinary quadratic nodes and no other
singularities.  Several nodes in the same member are allowed.  The total
space and its morphism to the pencil are the actual schemes
\[
 \beta:\widetilde M=\operatorname{Bl}_B M\longrightarrow M,
 \qquad f:\widetilde M\longrightarrow\mathbb P^1.
\]
Let $E$ be the exceptional divisor and put
\[
 F=f^*c_1(\mathcal O_{\mathbb P^1}(1))=\beta^*\lambda-E,
 \qquad \widetilde a=\beta^*\lambda+F=2\beta^*\lambda-E.
\]
The incidence embedding $(\beta,f):\widetilde M\hookrightarrow
M\times\mathbb P^1$ shows that $\widetilde a$ is ample.  The fibres are
the original members of the pencil, since $B$ is Cartier in each member.
The morphism $f$ is flat, since the local rings of its integral total
space are torsion-free over the local discrete valuation rings of the
smooth base curve.

Such a pencil exists after taking a sufficiently high power of any given
ample line bundle.  Indeed, SGA~7, Expos\'e~XVII, Theorem~2.5.1 gives a
Lefschetz embedding after a further multiple of degree at least two, and
the incidence description is given in Expos\'e~XVIII, \S3.1
\cite{SGA7II}.  For completeness, the connectedness requirements can be
imposed uniformly by choosing the power sufficiently high that
$H^1(M,L^{-1})=H^2(M,L^{-2})=0$, using Serre duality and Serre
vanishing.  The divisor sequence gives $H^0(T,\mathcal O_T)=k$ for
every member $T$, and the Koszul sequence of the two base equations gives
$H^0(B,\mathcal O_B)=k$.  A threefold with only isolated hypersurface
nodes is normal; a connected normal member is therefore integral.  The
base is smooth, so its connectedness also implies integrality.

The characteristic-two case is included.  The local equation of a
threefold member is a power series in \emph{four} regular parameters on
the smooth fourfold.  Its quadratic term is equivalent over $k$ to
$x_1x_2+x_3x_4$, whose projective zero locus is a smooth quadric surface.
SGA~7, Expos\'e~XVIII, \S3.2 explicitly includes characteristic two when
the total dimension is even.  Thus the node blowups used below have
smooth exceptional quadrics in every characteristic under consideration.

We shall also use the elementary primitive pullback calculation
\begin{equation}
 \beta^*P_a^2(M)\subset P_{\widetilde a}^2(\widetilde M),
 \qquad q_{\widetilde M}(\beta^*z,\beta^*w)=q_M(z,w).
 \label{eq:generic-primitive-pullback}
\end{equation}
To verify the first assertion, divisors on $\widetilde M$ are generated
numerically by $\beta^*N^1(M)$ and $E$, and
$\beta_*E=0$, $\beta_*(E^2)=-[B]=-\lambda^2$.  Consequently
\[
 q_{\widetilde M}(\beta^*z,\widetilde a\,\beta^*D)
       =2\deg_M(z\lambda D)=0,
 \qquad
 q_{\widetilde M}(\beta^*z,\widetilde a E)
       =\deg_M(z\lambda^2)=0.
\]
The equality of Gram forms follows from the projection formula.

\subsection{The complete vertical space and its local form}

Put $K=k(\mathbb P^1)$, let $T_\eta=\widetilde M\times_{\mathbb P^1}
\operatorname{Spec}K$, and fix an algebraic closure $\overline K$ of
$K$.  Define
\begin{align*}
 \mathcal V_f&=\operatorname{im}\left(
   \bigoplus_{t\in\mathbb P^1(k)}CH^1(\widetilde M_t)_{\mathbb Q}
                    \longrightarrow CH^2(\widetilde M)_{\mathbb Q}\right),\\
 W&=N^2(\widetilde M)_{\mathbb Q},\qquad
 V=\operatorname{im}(\mathcal V_f\longrightarrow W),\qquad
 V_0=\operatorname{rad}(q_{\widetilde M}|_V).
\end{align*}
On a singular integral fibre, $CH^1$ here means Weil divisors modulo
rational equivalence.  Every element of the direct sum has finite
support.  Chow localization and passage to the generic point give
\begin{equation}
 \mathcal V_f=\ker\left(CH^2(\widetilde M)_{\mathbb Q}
                        \longrightarrow CH^2(T_\eta)_{\mathbb Q}\right),
 \qquad
 CH^2(\widetilde M)_{\mathbb Q}\longrightarrow CH^2(T_\eta)_{\mathbb Q}
       \text{ is surjective}.
 \label{eq:generic-localization}
\end{equation}
The surjectivity follows by taking closures of cycles.  A rational
equivalence at the generic point spreads over a nonempty open subset of
the base, which proves the kernel assertion.  These are the usual
localization operations on the actual schemes \cite{Fulton}.

\begin{lemma}[Vertical sum of squares]
\label{lem:generic-vertical-squares}
For each node $x$ of a fibre there is a rational linear functional
$\delta_x:V\to\mathbb Q$, determined up to a choice of the order of two
rulings, such that
\begin{equation}
 q_{\widetilde M}(v,w)=\sum_x\delta_x(v)\delta_x(w),
 \qquad
 V_0=\bigcap_x\ker\delta_x.
 \label{eq:generic-vertical-squares}
\end{equation}
In particular, $V$ is positive semidefinite over $\mathbb Q$ and
$\mathbb R$.  This lemma does not use \textnormal{(Tdiv)} and remains
valid for a projective morphism from any smooth projective fourfold to a
smooth curve with integral fibres of the stated nodal type.
\end{lemma}

\begin{proof}
Fix a nodal fibre $T$, and blow up its nodes in the smooth total
fourfold:
\[
 b:M'\longrightarrow\widetilde M.
\]
Write $P_x\simeq\mathbb P^3$ for the exceptional divisors, $h_x$ for
their hyperplane classes, and $T'$ for the strict transform of $T$.
The latter is smooth, and
\[
 b^*T=T'+2\sum_xP_x,\qquad
 Q_x=T'\cap P_x\simeq\mathbb P^1\times\mathbb P^1.
\]
The multiplicity two is the multiplicity of the defining equation of
$T$ at the node.  Smoothness of $T'$ near $Q_x$ follows directly from
the blowup charts and the smoothness of the projectivized quadratic
tangent cone.  Choose ruling classes $u_x,v_x$ on $Q_x$.  Then
\[
 u_x^2=v_x^2=0,\quad\deg(u_xv_x)=1,\quad
 h_x|_{Q_x}=u_x+v_x,\quad Q_x|_{Q_x}=-u_x-v_x,
 \quad T'|_{T'}=-2\sum_xQ_x.
\]

Let $\alpha$ be a codimension-two Chow class supported on $T$, and let
$D$ be the divisor on $T'$ obtained by strict transform.  If
$i:T'\hookrightarrow M'$ and $j_x:P_x\hookrightarrow M'$ are the
inclusions, localization away from the exceptional divisors gives an
equality of actual Chow classes
\begin{equation}
 b^*\alpha=i_*D+\sum_xj_{x*}(c_xh_x),\qquad c_x\in\mathbb Q.
 \label{eq:generic-node-lift}
\end{equation}
Here $CH^1(\mathbb P^3)_{\mathbb Q}=\mathbb Q h_x$ supplies all
possible exceptional corrections.  Write
$D|_{Q_x}=a_xu_x+b_xv_x$.  The contribution of $x$ to the square of
the right side of \eqref{eq:generic-node-lift} is
\[
 -4a_xb_x+2c_x(a_x+b_x)-c_x^2.
\]
Indeed, the three terms are respectively the self-intersection of
$i_*D$, its twice mixed intersection with $j_{x*}(c_xh_x)$, and the
self-intersection of that exceptional class.  Since
$b_*j_{x*}h_x=0$, the projection formula says
$q_{M'}(b^*\alpha,j_{x*}h_x)=0$.  Its expansion gives
$c_x=a_x+b_x$.  Thus the contribution is exactly
$(a_x-b_x)^2$.

Pullback by $b$ preserves middle intersection degrees.  We have proved
\[
 q_{\widetilde M}(\alpha,\alpha)=
                  \sum_{x\in\operatorname{Sing}T}(a_x-b_x)^2.
\]
For a smooth fibre the analogous pairing is zero, because its normal
line bundle in the total space is trivial.  Distinct fibres have zero
mixed intersection.  It follows that any actual vertical class has
square $\sum_x\delta_x^2$, with $\delta_x=a_x-b_x$.

If a vertical representative is numerically zero, its square is zero,
so all its rational charges are zero.  The charges therefore descend
to $V$ independently of the representative.  Fixed choices of ruling
orders make them additive.  Polarization gives
\eqref{eq:generic-vertical-squares}, including its radical assertion.
\end{proof}

\begin{corollary}[Actual Chow survival]
\label{cor:generic-negative-survival}
Let $Z_1,\ldots,Z_r\in CH^2(M)_{\mathbb Q}$ have a negative-definite
Gram matrix.  Pullback followed by restriction is injective on their
rational span in both $CH^2(T_\eta)_{\mathbb Q}$ and
$CH^2(T_{\overline K})_{\mathbb Q}$.
\end{corollary}

\begin{proof}
If a nonzero rational combination of the pullbacks restricts to zero,
\eqref{eq:generic-localization} makes it vertical.  Its square is
nonnegative by Lemma~\ref{lem:generic-vertical-squares}, whereas its
square equals the strictly negative square of the corresponding
combination on $M$.  This is impossible.  A Chow relation over
$\overline K$ descends to a finite extension $K'/K$.  Proper
pushforward composed with flat pullback multiplies by $[K':K]$,
including its inseparable degree.  Rational coefficients therefore
reduce a relation over $\overline K$ to one over $K$.
\end{proof}

\subsection{The entire vertical radical}

\begin{lemma}[Divisor Tate and one-cycles]
\label{lem:generic-one-cycles}
Assume \textnormal{(Tdiv)}.  A numerically trivial rational one-cycle
on a smooth projective variety has zero $\ell$-adic cycle class.
\end{lemma}

\begin{proof}
Let $Z$ have dimension $d\ge2$, let $c$ be an ample divisor, and let
$w$ be the one-cycle.  Descend $Z,c,w$ to a finitely generated field,
enlarging it to define a basis of geometric numerical divisor classes.
The inverse image of $\operatorname{cl}(w)$ under the hard Lefschetz
isomorphism
\[
 c^{d-2}:H^2(Z,\mathbb Q_\ell(1))
                   \xrightarrow{\sim}H^{2d-2}(Z,\mathbb Q_\ell(d-1))
\]
is Galois invariant.  By \textnormal{(Tdiv)}, it is in the
$\mathbb Q_\ell$-span of divisor classes.  On this span, the form
$\deg(c^{d-2}DD')$ is nondegenerate by the divisor index theorem.
Here one uses the classical equality of numerical and homological
equivalence for divisors.  Its pairing with every divisor is zero
because $w$ is numerically trivial.  The inverse image, and hence
$\operatorname{cl}(w)$, vanishes.  The assertion for a curve is
immediate from its fundamental class.
\end{proof}

\begin{proposition}[Exact vertical radical]
\label{prop:generic-vertical-radical}
Under \textnormal{(Tdiv)}, for the nodal ample pencil above,
\begin{equation}
 V_0=F\beta^*N^1(M)_{\mathbb Q},\qquad
 \dim V_0=\rho(M).
 \label{eq:generic-exact-radical}
\end{equation}
\end{proposition}

\begin{proof}
For a divisor $D$ on $M$, the class $U_D=F\beta^*D$ has a
representative on a smooth fibre and has zero charges, so lies in
$V_0$.  If $D_1,\ldots,D_\rho$ is a rational basis of $N^1(M)$,
then
\begin{equation}
 q_{\widetilde M}(U_D,\beta^*(aD_i))
       =t\deg_M(a^2DD_i).
 \label{eq:generic-divisor-test-matrix}
\end{equation}
The divisor index theorem makes this test matrix nonsingular.
Consequently the map $D\mapsto U_D$ is injective and its image has
dimension $\rho(M)$.

We prove that this image is the whole radical.  For any member $T$,
the complement $M\setminus T$ is a smooth affine fourfold.  Affine
cohomological dimension gives $H^j(M\setminus T,\mathbb Q_\ell)=0$
for $j>4$ \cite[IV, Theorem~6.4]{DeligneArcata}.  Poincar\'e duality
on this smooth open variety gives
$H_c^i(M\setminus T,\mathbb Q_\ell)=0$ for $i<4$.  The
open--closed sequence therefore proves that the actual restriction map
\begin{equation}
 H^2(M,\mathbb Q_\ell(1))\xrightarrow{\sim}
 H^2(T,\mathbb Q_\ell(1))
 \label{eq:generic-singular-weak-lefschetz}
\end{equation}
is an isomorphism, including when $T$ is singular.  No duality on the
singular member is used.

Suppose first that $T$ is nodal.  Let $g:T'\to T$ be its blowup at
the finite node set $\Sigma$, with exceptional divisor
$Q=\coprod_xQ_x$.  The proper blowup square has the triangle
\[
 \mathbb Q_{\ell,T}\longrightarrow
 Rg_*\mathbb Q_{\ell,T'}\oplus\mathbb Q_{\ell,\Sigma}
 \longrightarrow Rg_*\mathbb Q_{\ell,Q}\longrightarrow.
\]
This particular triangle needs no general resolution theorem: by
proper base change its assertion at a node is the elementary triangle
$\mathbb Q_\ell\to R\Gamma(Q_x,\mathbb Q_\ell)\oplus
\mathbb Q_\ell\to R\Gamma(Q_x,\mathbb Q_\ell)$, whose second
map is the difference of restriction and the constant-class map.
Away from the nodes the assertion is the identity.  Since
$H^1(Q_x,\mathbb Q_\ell)=0$, its long exact sequence yields
\begin{equation}
 0\longrightarrow H^2(T,\mathbb Q_\ell(1))
 \xrightarrow{g^*}H^2(T',\mathbb Q_\ell(1))
 \longrightarrow\bigoplus_xH^2(Q_x,\mathbb Q_\ell(1)).
 \label{eq:generic-node-descent}
\end{equation}

Let $\alpha$ be a vertical class on $T$ all of whose charges vanish,
and let $D$ be its strict-transform divisor on $T'$.  Then
$D|_{Q_x}=a_x(u_x+v_x)$.  The class
\[
 d=\operatorname{cl}(D)+\sum_xa_x\operatorname{cl}(Q_x)
                       \in H^2(T',\mathbb Q_\ell(1))
\]
restricts to zero on every $Q_x$.  By
\eqref{eq:generic-node-descent} and
\eqref{eq:generic-singular-weak-lefschetz}, it is the pullback of a
unique $\gamma\in H^2(M,\mathbb Q_\ell(1))$.

Descend these finite data and the divisor basis $D_j$ to a finitely
generated field, enlarged so that the exceptional divisors and all
cycles used are defined.  The class $d$ is Galois invariant, and the
two uniqueness statements make $\gamma$ invariant.  Applying
\textnormal{(Tdiv)} to the smooth fourfold $M$ gives
\[
 \gamma=\sum_j c_j\operatorname{cl}(D_j),\qquad c_j\in\mathbb Q_\ell.
\]
Let $a_T:T'\to\widetilde M$ be the composite with the fibre
inclusion.  The exceptional surfaces $Q_x$ push forward to zero as
cycles, and $a_{T*}[T']=F$.  Proper pushforward between the smooth
varieties $T'$ and $\widetilde M$, followed by the projection formula,
therefore gives
\begin{equation}
 \operatorname{cl}_{\widetilde M}(\alpha)
     =a_{T*}d
     =F\beta^*\gamma
     =\sum_jc_j\operatorname{cl}_{\widetilde M}(U_{D_j}).
 \label{eq:generic-radical-cohomology}
\end{equation}
Intersecting with $\beta^*(aD_i)$ makes the left side a rational
vector and the coefficient matrix the invertible rational matrix in
\eqref{eq:generic-divisor-test-matrix}.  Thus every $c_j$ is rational.
Equality of cycle classes implies numerical equality, so
$[\alpha]_{\rm num}=\sum_jc_jU_{D_j}$ in $W$.  For a smooth member,
the same proof starts with its divisor class and
\eqref{eq:generic-singular-weak-lefschetz}, without a node blowup.

An arbitrary element of $V_0$ has an actual finite vertical
representative.  Lemma~\ref{lem:generic-vertical-squares} says that
each of its charges is zero.  Apply the preceding argument fibre by
fibre and sum.  This proves the reverse inclusion in
\eqref{eq:generic-exact-radical}.
\end{proof}

\subsection{Admissible spreads and the full geometric class kernel}

Define the group of admissible spreads and its actual generic image by
\[
 \mathcal A_f=\{Z\in CH^2(\widetilde M)_{\mathbb Q}:
                               [Z]_{\rm num}\in V^\perp\},\qquad
 G_f=\operatorname{im}(\mathcal A_f\longrightarrow CH^2(T_\eta)_{\mathbb Q}).
\]
Neither group is asserted to be finite dimensional.  For admissible
spreads $Z,W$, set
\begin{equation}
 h_f(Z|_{T_\eta},W|_{T_\eta})=\deg_{\widetilde M}(ZW).
 \label{eq:generic-pairing-definition}
\end{equation}

\begin{theorem}[Full admissible pairing]
\label{thm:full-admissible-pairing}
The pairing \eqref{eq:generic-pairing-definition} is well defined,
and there is a canonical isometry
\begin{equation}
 (G_f/\operatorname{rad}h_f,h_f)
          \simeq (V^\perp/V_0,\overline q_{\widetilde M}).
 \label{eq:generic-canonical-quotient}
\end{equation}
These assertions use no \textnormal{(Tdiv)}.  Under
\textnormal{(Tdiv)}, its domain equals the entire group
\begin{equation}
 G_f=A_{f,\ell}:=
 \ker\left(CH^2(T_\eta)_{\mathbb Q}
       \longrightarrow H^4(T_{\overline K},\mathbb Q_\ell(2))\right),
 \label{eq:generic-full-kernel}
\end{equation}
and its finite-dimensional nondegenerate quotient has index
\begin{equation}
 n_-(A_{f,\ell}/\operatorname{rad}h_f,h_f)=\nu(M,a).
 \label{eq:generic-full-index}
\end{equation}
\end{theorem}

\begin{proof}
If $Z'$ and $Z$ are two admissible spreads of the same generic Chow
class, localization makes $Z'-Z$ vertical.  Its numerical class lies
in $V\cap V^\perp=V_0$ and pairs to zero with every admissible
spread.  Changing either spread therefore leaves the pairing
unchanged.  The map
\[
 \tau:G_f\longrightarrow V^\perp/V_0,\qquad
 \tau(Z|_{T_\eta})=[Z]_{\rm num}\bmod V_0
\]
is likewise well defined and is surjective: every numerical class has
an actual Chow representative.  The middle numerical form on $W$ is
nondegenerate, so
\[
 \operatorname{rad}(q_{\widetilde M}|_{V^\perp})
       =V^\perp\cap(V^\perp)^\perp=V^\perp\cap V=V_0.
\]
It follows that $\ker\tau=\operatorname{rad}h_f$, proving
\eqref{eq:generic-canonical-quotient}.

Now assume \textnormal{(Tdiv)}.  Let $\xi=Z|_{T_\eta}\in G_f$.
Let $i:T_{\overline K}\hookrightarrow M_{\overline K}$ be the
smooth generic hyperplane inclusion.  For every divisor $D$ on $M$,
\begin{equation}
 \deg_{M_{\overline K}}(i_*\xi\cdot D)
       =\deg_{\widetilde M}(ZF\beta^*D)=0.
 \label{eq:generic-fibre-degree}
\end{equation}
Numerical divisor groups are unchanged by an extension of
algebraically closed ground fields, so these are all numerical divisor
tests on $M_{\overline K}$.  The one-cycle $i_*\xi$ is numerically
trivial, and Lemma~\ref{lem:generic-one-cycles} gives
$\operatorname{cl}(i_*\xi)=0$.  Weak Lefschetz and duality for the
smooth generic threefold and smooth fourfold identify
\[
 i_*:H^4(T_{\overline K},\mathbb Q_\ell(2))
                  \xrightarrow{\sim}H^6(M_{\overline K},\mathbb Q_\ell(3)).
\]
This is the dual of the isomorphism in degree two.  Thus
$\operatorname{cl}(\xi)=0$, proving $G_f\subset A_{f,\ell}$.

Conversely, take $\xi\in A_{f,\ell}$ and any actual Chow spread
$Z$ on $\widetilde M$.  The zero geometric cycle class gives zero
degree against every divisor restricted from $M$.  By
\eqref{eq:generic-fibre-degree} and
Proposition~\ref{prop:generic-vertical-radical}, the numerical class
of $Z$ annihilates $V_0$.  Choose any rational complement $V_+$ of
$V_0$ in $V$.  Its restricted form is positive definite by
Lemma~\ref{lem:generic-vertical-squares}.  Choose a basis of $V_+$
represented by actual vertical cycles.  Subtract from $Z$ its
orthogonal projection onto this basis, using the inverse of its
rational Gram matrix.  The resulting actual spread annihilates
$V_+$ and $V_0$, hence all of $V$, and has the same generic Chow
class because the correction is vertical.  This proves
\eqref{eq:generic-full-kernel} on the full group stated there.

It remains to compute the index.  Let $j:E\hookrightarrow
\widetilde M$ and $r:E\to B$ be the exceptional inclusion and
projection.  The Chow blowup formula, together with
$\mathcal O_E(E)=\mathcal O_E(-1)$, gives
\begin{align*}
 CH^2(\widetilde M)_{\mathbb Q}
    &=\beta^*CH^2(M)_{\mathbb Q}\oplus j_*r^*CH^1(B)_{\mathbb Q},\\
 q_{\widetilde M}(\beta^*z,j_*r^*D)&=0,\qquad
 q_{\widetilde M}(j_*r^*D,j_*r^*D')=-\deg_B(DD').
\end{align*}
The two numerical forms are nondegenerate, so this descends to
\begin{equation}
 (W,q_{\widetilde M})\simeq
 (N^2(M),q_M)\perp(N^1(B),-q_B).
 \label{eq:generic-blowup-form}
\end{equation}
The divisor index theorem on the connected surface $B$ gives exactly
one negative direction to $-q_B$.  The same theorem on $M$ gives
\[
 N^2(M)=aN^1(M)\perp P_a^2(M),\qquad
 n_-(W)=\rho(M)+\nu(M,a).
\]
Split off the positive space $V_+$ from $W$.  The remaining
nondegenerate space contains the totally isotropic space $V_0$ of
dimension $\rho(M)$.  A Witt decomposition extends a basis of
$V_0$ to that many hyperbolic pairs, each contributing one negative
direction.  The remaining form is $V^\perp/V_0$.  Therefore
\[
 n_-(V^\perp/V_0)=n_-(W)-\dim V_0=\nu(M,a),
\]
which proves \eqref{eq:generic-full-index}.
\end{proof}

\begin{remark}[The field and the domain]
The domain in \eqref{eq:generic-full-kernel} is
$CH^2(T_\eta)_{\mathbb Q}$, with target the cohomology of the
geometric generic fibre.  We have not defined a pairing on all of
$CH^2(T_{\overline K})_{\mathbb Q}$ by the same fixed-model
construction.  Corollary~\ref{cor:generic-negative-survival} does
assert that the chosen negative packets remain nonzero after
geometric generic base change.  These are distinct assertions.  Also,
$h_f$ is a lift-intersection pairing on homologically trivial generic
classes, not the numerical cycle pairing of a threefold.
\end{remark}

\subsection{Actual correction and the preserved cycle}

\begin{proposition}[Schur correction with the same generic Chow class]
\label{prop:generic-schur}
Assume \textnormal{(Tdiv)}.  Let $Z_1,\ldots,Z_r\in
CH^2(M)_{\mathbb Q}$ have numerically $a$-primitive classes, and let
$G=(q_M(Z_i,Z_j))$.  Choose actual vertical representatives
$V_1,\ldots,V_s$ of a rational complement $V_+$ of $V_0$ in $V$.
Set
\[
 B_{ab}=q_{\widetilde M}(V_a,V_b),\qquad
 C_{ia}=q_{\widetilde M}(\beta^*Z_i,V_a).
\]
Then $B$ is positive definite, and the actual rational cycles
\begin{equation}
 \widehat Z_i=\beta^*Z_i-\sum_{a,b}C_{ia}(B^{-1})_{ab}V_b
 \label{eq:generic-schur-cycle}
\end{equation}
are admissible, satisfy
\begin{equation}
 \widehat Z_i|_{T_\eta}=\beta^*Z_i|_{T_\eta}
                           \quad\text{in }CH^2(T_\eta)_{\mathbb Q},
 \label{eq:generic-schur-same-class}
\end{equation}
and have Gram matrix
\begin{equation}
 \bigl(h_f(\widehat Z_i|_{T_\eta},\widehat Z_j|_{T_\eta})\bigr)
                              =G-CB^{-1}C^{\mathsf t}.
 \label{eq:generic-schur-gram}
\end{equation}
In particular, every negative-definite primitive packet remains
negative definite on exactly the same generic Chow classes.
\end{proposition}

\begin{proof}
For every divisor $D$ on $M$, primitivity gives
\[
 q_{\widetilde M}(\beta^*Z_i,F\beta^*D)
                         =t\deg_M(Z_i aD)=0.
\]
The exact radical formula therefore makes $\beta^*Z_i$ orthogonal
to $V_0$.  The correction in \eqref{eq:generic-schur-cycle}
annihilates $V_+$ by construction and preserves orthogonality to
$V_0$, since $V_0$ annihilates all of $V$.  Thus the corrected
cycle is admissible.  Localization proves
\eqref{eq:generic-schur-same-class}.  Direct expansion gives
\eqref{eq:generic-schur-gram}.  For a nonzero real column vector $u$,
\[
 u^{\mathsf t}(G-CB^{-1}C^{\mathsf t})u
   =u^{\mathsf t}Gu-(C^{\mathsf t}u)^{\mathsf t}B^{-1}(C^{\mathsf t}u).
\]
If $G$ is negative definite, the first term is strictly negative
and the second subtracted term is nonnegative.  The correction is
empty if $V_+=0$.
\end{proof}

The equality of generic Chow classes in
\eqref{eq:generic-schur-same-class} is stronger than equality of
their common zero cohomology class.  However,
\eqref{eq:generic-schur-gram} is generally not an isometry.  The
primitive pullbacks annihilate $V_0$; they need not annihilate all of
$V$.  Neither this correction nor generic restriction supplies a
Chow retraction from the generic threefold to $M$.

\subsection{The entire anti-invariant kernel on the same carrier}

We now take the actual carrier $Y=Y_n$ of
Theorem~\ref{thm:carrier-existence}, with its free involution $\sigma$,
invariant ample class $H$, and finite \'etale quotient
$\pi:Y\to S$.  Let $A$ be the descended ample line bundle on $S$
with $\pi^*c_1(A)=H$.  A sufficiently high Lefschetz pencil in
$|A^t|$ pulls back to a pencil in $|tH|$.  Its base
$B=\pi^{-1}(B_S)$ is smooth.  The high-power divisor and Koszul
vanishing argument given above proves that $B$ and all pulled-back
members are connected.  Each singular quotient member has one node;
its preimage has two nodes exchanged by $\sigma$.  Thus the
pulled-back members are integral and satisfy all the nodal hypotheses
used above.  This argument is valid in characteristic two: the acting
group is the constant \'etale group of order two.

Blowing up the base gives
\[
 \beta:\widetilde Y=\operatorname{Bl}_B Y\longrightarrow Y,
 \qquad f:\widetilde Y\longrightarrow\mathbb P^1,
 \qquad T_\eta=\widetilde Y_\eta.
\]
Blowup commutes with \'etale base change, so the involution remains
free on this smooth total space.  The actual classes are
\[
 F=t\beta^*H-E_B,\qquad
 \widetilde H=t\beta^*H+F=2t\beta^*H-E_B.
\]
They have the properties already proved for a nodal ample pencil.

\begin{theorem}[Exact anti-invariant generic index]
\label{thm:anti-generic-index}
Assume \textnormal{(Tdiv)} and set
\[
 A^-_{f,\ell}=\ker\left(CH^2(T_\eta)_{\mathbb Q}
             \longrightarrow H^4(T_{\overline K},\mathbb Q_\ell(2))
                     \right)^-.
\]
Actual admissible spreads define $h_f$ on this whole group.  With
$W=N^2(\widetilde Y)_{\mathbb Q}$ and $V$ its complete vertical
subspace, there is a canonical isometry
\begin{equation}
 (A^-_{f,\ell}/\operatorname{rad}(h_f|_{A^-_{f,\ell}}),h_f)
       \simeq ((W^-\cap V^\perp)/V_0^-,\overline q_{\widetilde Y}),
 \label{eq:generic-anti-canonical}
\end{equation}
and
\begin{equation}
 n_-(A^-_{f,\ell}/\operatorname{rad}(h_f|_{A^-_{f,\ell}}),h_f)
      =n_-(P_H^2(Y)^-,q_Y)
      =n_-(N^2(Y)^-,q_Y)-\rho^-(Y),
 \label{eq:generic-anti-index}
\end{equation}
where $\rho^-(Y)=\dim N^1(Y)_{\mathbb Q}^-$.  In particular the
index is independent of the eligible quotient pencil, its degree and
its number of nodes.  It is also independent of the choice of
invariant ample class on this fixed pair $(Y,\sigma)$.
\end{theorem}

\begin{proof}
The involution preserves $W,V,q$, and $V_0$.  Over $\mathbb Q$ its
eigenspaces split and are orthogonal, including in characteristic
two.  The exact radical formula gives
\[
 V_0^-=F\beta^*N^1(Y)^-,\qquad \dim V_0^-=\rho^-(Y).
\]
By Theorem~\ref{thm:full-admissible-pairing}, every class in the
full homological kernel has an admissible spread.  If the generic
class is anti-invariant, applying $(1-\sigma^*)/2$ to a spread makes
it an actual anti-invariant spread of that same class and preserves
admissibility.  The proof of
\eqref{eq:generic-canonical-quotient}, restricted to this orthogonal
eigenspace, now gives \eqref{eq:generic-anti-canonical}.

The surface blowup decomposition is equivariant, hence
\[
 (W^-,q_{\widetilde Y})\simeq
 (N^2(Y)^-,q_Y)\perp(N^1(B)^-,-q_B).
\]
The ample class $H|_B$ is invariant.  Every anti-invariant divisor
on $B$ is orthogonal to it; surface Hodge index makes $q_B$
negative definite on $N^1(B)^-$.  Thus the second summand above
is positive definite and contributes no negative index.  On $Y$,
the divisor index theorem gives the orthogonal decomposition
\[
 N^2(Y)^-=HN^1(Y)^-\perp P_H^2(Y)^-.
\]
Indeed anti-invariant divisors are orthogonal to $H$ for the form
$\deg_Y(H^2DD')$, so $HN^1(Y)^-$ is negative definite of
dimension $\rho^-(Y)$.  Consequently
\[
 n_-(W^-)=\rho^-(Y)+n_-(P_H^2(Y)^-).
\]
The radical of $q|_{V^-}$ is exactly $V_0^-$: a vector in its
radical also annihilates $V^+$ by eigenspace orthogonality.  Split
off a positive complement to $V_0^-$ in $V^-$ and perform Witt
reduction by $V_0^-$.  This removes exactly $\rho^-(Y)$ negative
directions.  Applying \eqref{eq:generic-anti-canonical} gives
\eqref{eq:generic-anti-index}.  The final expression in that
equation depends only on $(Y,\sigma)$.
\end{proof}

\begin{corollary}[The same amplified cycles on the generic threefold]
\label{cor:generic-amplified-packets}
Let $Z_1,\ldots,Z_r$ be actual numerically $h$-primitive cycles on
$X$, with Gram matrix $G$.  For $m=n/2$, define the actual classes
\[
 \xi_{j,a}=\left.\beta^*
       (p_{2j-1}^*Z_a-p_{2j}^*Z_a)\right|_{T_\eta},
 \qquad 1\le j\le m,\quad 1\le a\le r.
\]
Under \textnormal{(Tdiv)}, these belong to $A^-_{f,\ell}$ and their
pairing matrix is
\begin{equation}
 2e_n \mathrm{Id}_m\otimes G-CB_+^{-1}C^{\mathsf t},
 \label{eq:generic-amplified-schur}
\end{equation}
where $B_+$ is the positive Gram matrix of actual anti-invariant
vertical cycles.  If $G$ is negative definite, all $mr$ classes are
independent and form a negative-definite packet.  Their images remain
independent in $CH^2(T_{\overline K})_{\mathbb Q}$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:chow-amplification} gives numerically primitive
anti-invariant actual cycles on $Y$ and their Gram matrix
$2e_n\mathrm{Id}_m\otimes G$.  They annihilate $V_0^-$ after pullback because
\[
 q_{\widetilde Y}(\beta^*\alpha,F\beta^*D)
                      =t\deg_Y(\alpha HD)=0.
\]
Choose a rational complement to $V_0^-$ in $V^-$ and actual
vertical representatives of its basis; applying
$(1-\sigma^*)/2$ makes the representatives anti-invariant in Chow.
The Schur correction of Proposition~\ref{prop:generic-schur} stays
anti-invariant, annihilates $V^-$, and annihilates $V^+$ by
orthogonality.  It is therefore admissible and gives
\eqref{eq:generic-amplified-schur} without changing any $\xi_{j,a}$.
Negative definiteness follows from the same Schur calculation.
Independence over the geometric generic field follows from
Corollary~\ref{cor:generic-negative-survival} applied on $Y$ before
the vertical correction.
\end{proof}

\subsection{Exact residual inertia and its quantifiers}

\begin{theorem}[Exact retained and residual negative index]
\label{thm:flagship-inertia}
Fix $(X,h)$ and, for each permitted $n\in4\mathbb Z_{>0}$, choose
an actual carrier $Y_n$ of Theorem~\ref{thm:carrier-existence} and an
eligible quotient pencil on it.  Let $R_n$ be the numerical image of
the actual residual Chow idempotent of
Theorem~\ref{thm:residual-splitting}, and put
\[
 r_n=n_-(R_n,q_{Y_n}),\qquad
 I_n=n_-(A^-_{f_n,\ell}/\operatorname{rad}(h_{f_n}|_{A^-_{f_n,\ell}}),h_{f_n}).
\]
Under \textnormal{(Tdiv)},
\begin{equation}
 I_n=\frac n2\,\nu(X,h)+r_n,
 \qquad r_n\in\mathbb Z_{\ge0}.
 \label{eq:flagship-exact-index}
\end{equation}
The orthogonal decomposition defining $R_n$ is an assertion at the
fourfold numerical stage.  The passage to the generic threefold is
the full-kernel index identity above, with the actual-class
preservation and Gram correction in
\eqref{eq:generic-amplified-schur}.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:residual-splitting} gives
\[
 (P_H^2(Y_n)^-,q_{Y_n})\simeq
    \mathop{\perp}_{j=1}^{n/2}(P_h^2(X),2e_nq_X)
                                      \perp(R_n,q_{Y_n}).
\]
Inertia is additive for orthogonal direct sums, and $2e_n>0$.
Theorem~\ref{thm:anti-generic-index} identifies the negative index
of the left side with $I_n$.  This proves
\eqref{eq:flagship-exact-index}.
\end{proof}

\begin{corollary}[Fixed input and universal quantifiers]
\label{cor:generic-quantifiers}
Assume \textnormal{(Tdiv)}.
For a fixed $(X,h)$ and any chosen sequence of permitted carriers
with $n\to\infty$,
\begin{equation}
 I_n=o(n)\quad\Longleftrightarrow\quad
             \bigl[\nu(X,h)=0\ \text{ and }\ r_n=o(n)\bigr].
 \label{eq:generic-fixed-quantifier}
\end{equation}
Fix also $k$.  The following two assertions are equivalent:
\begin{enumerate}
\item Every smooth projective fourfold over $k$ has positive-definite
      numerical primitive middle form for every ample polarization.
\item For every $(X,h)$ over $k$, some sequence of permitted actual
      carriers, with $n$ tending to infinity through multiples of
      four, satisfies $I_n=o(n)$.
\end{enumerate}
If the first assertion holds, in fact $I_n=0$ for every permitted
carrier and every eligible pencil.  The same equivalence holds with
both assertions quantified over all algebraically closed fields of a
fixed positive characteristic.
\end{corollary}

\begin{proof}
Divide \eqref{eq:flagship-exact-index} by $n$.  Both terms are
nonnegative, and $\nu(X,h)$ is fixed.  This proves
\eqref{eq:generic-fixed-quantifier}.  The second universal assertion
therefore implies $\nu(X,h)=0$ for every input.  The primitive form
is nondegenerate, since its orthogonal complement $hN^1(X)$ is
nondegenerate by divisor Hodge index; zero negative index is
equivalent to positive definiteness.  Conversely, the first
universal assertion applies to every actual smooth fourfold $Y_n$,
and hence to its anti-invariant primitive subspace.  Its negative
index is zero, and Theorem~\ref{thm:anti-generic-index} gives
$I_n=0$.  The argument is unchanged under the larger field
quantifier.
\end{proof}

\begin{proposition}[What a positive index would exhibit]
\label{prop:generic-countercycle-threshold}
Assume \textnormal{(Tdiv)}.  If $I_n>0$ for an actual permitted carrier,
then that carrier $Y_n$
contains an actual rational cycle $Z$ with numerically
$H$-primitive class and $\deg_{Y_n}(Z^2)<0$.  Under
the same assumption, its cohomology class is nonzero and primitive.
No such cycle is constructed by the index identity alone.
\end{proposition}

\begin{proof}
A negative real direction in the rational primitive space has a
rational negative direction, because the strict negative cone is
open.  Choose an actual Chow representative $Z$.  Primitivity
makes $HZ$ a numerically trivial one-cycle.  By
Lemma~\ref{lem:generic-one-cycles}, $H\operatorname{cl}(Z)=0$.
The negative degree of $Z^2$ forces $\operatorname{cl}(Z)\ne0$ by
compatibility of cycle classes with intersection degrees.
\end{proof}

\subsection{The remaining sign}

For a fixed nodal ample pencil on $M$, Theorem~\ref{thm:full-admissible-pairing}
gives, under \textnormal{(Tdiv)},
\[
 h_f(\xi,\xi)\ge0\text{ for every }\xi\in A_{f,\ell}
                    \quad\Longleftrightarrow\quad \nu(M,a)=0.
\]
Thus the construction locates the original sign problem on actual
homologically trivial generic cycles.  It supplies neither a sign
proof nor an independent upper bound for $I_n$ or $r_n$.

There are three particularly relevant domain checks.  First,
$HN^1(Y)^-$ already has $\rho^-(Y)$ negative directions, but these
are removed by primitivity and cannot be counted in $I_n$.  More
explicitly, if $0\ne D\in N^1(Y)^-$, then
\[
 q_{\widetilde Y}(\beta^*(HD),F\beta^*D)
                   =t\deg_Y(H^2D^2)<0.
\]
Since $F\beta^*D\in V_0^-$, adding a vertical cycle cannot repair
this failure of admissibility.  Second, the nodal vertical form is
positive semidefinite, with the exceptional multiplicity-two term
retained in Lemma~\ref{lem:generic-vertical-squares}.  Third, the
anti-invariant base-surface contribution to a blowup is
$(N^1(B)^-,-q_B)$ and is positive definite.  These contributions
therefore provide no counterexample in the stated domain.

The admissible-spread pairing itself is a special case of an existing
construction.  For a curve base, relative dimension three and
codimension two, Kahn's admissibility condition is vertical
orthogonality together with numerical triviality on the generic
fibre \cite[Definition~2.2]{KahnHeights}.  The latter is automatic
here: any generic divisor extends by closure to a Cartier divisor
$D$ on the smooth total space, and its generic degree against an
admissible spread $Z$ equals $\deg(ZFD)=0$.  Thus $\mathcal A_f$
is exactly that admissible group with rational coefficients, and
$h_f$ is the degree of Kahn's pairing
\cite[Proposition~2.8 and Definition~2.10]{KahnHeights}.  The vertical correction and the ordinary-node square have already been studied in \cite[Theorems~B and C]{HeightCorrection2026}, with the latter theorem stated for the single-node Lefschetz case in characteristic different from two. We include the local computation in full, for the present paired-node setting and every characteristic. The further content is the complete vertical radical under \textnormal{(Tdiv)}, the index on the full indicated domain, and its exact anti-invariant decomposition on the actual amplified carrier. No novelty is asserted for Schur elimination itself.

Zhang's characteristic-zero positivity theorem and its explicitly
conditional positive-characteristic extension do not provide the
missing sign here \cite[Theorem~1 and Remark~2]{ZhangHeights}.
An identification with a positive N\'eron--Tate pairing would require
an actual map on these Chow classes, control of the pairing on its
kernel, a specified ample polarization, and an exact comparison
including the vertical correction.  Such an identification is not
proved in this paper.

\section{The exact interface between the constructions}\label{sec:interface}

The two constructions can be applied successively, provided their inputs and outputs are kept distinct. This section records that consequence and identifies the cycle-level assertion that is not part of it.

\begin{corollary}[A normalized witness and its actual amplifications]\label{cor:sequential-witness}
Fix a prime $p$ and assume $\Tdiv$. If some smooth projective fourfold in characteristic $p$ has a negative numerical primitive direction, there are $V/\F_p$ and $u\in\CH^2(V)_\Q$ satisfying \eqref{eq:intro-normal}. For each $n\in4\Z_{>0}$ one can apply the equivariant construction to
\[
 X'=V_{\overline{\F}_p},\qquad L'=K_{X'},\qquad u'=u|_{X'},
\]
and then form its quotient pencil. The resulting full anti-invariant generic Chow pairing has index
\begin{equation}\label{eq:sequential-index}
 I_n=\frac n2\nu(X')+r_n\geq\frac n2,\qquad r_n\geq0.
\end{equation}
On its generic threefold the actual classes
\begin{equation}\label{eq:sequential-classes}
 \xi_j=\left.\beta_n^*(p_{2j-1}^*u'-p_{2j}^*u')\right|_{T_{\eta,n}},
 \qquad 1\leq j\leq n/2,
\end{equation}
are linearly independent and have admissible spreads with Gram matrix
\begin{equation}\label{eq:sequential-gram}
 -2e_n \mathrm{Id}_{n/2}-CB^{-1}C^{\mathsf t}.
\end{equation}
The vertical correction does not change any of the classes \eqref{eq:sequential-classes} in the generic Chow group.
\end{corollary}

\begin{proof}
The prime-field normal form supplies $(V,u)$. Its negative square makes $u'$ nonzero, so $\nu(X')\geq1$. Apply Theorems~\ref{thm:carrier-existence}, \ref{thm:chow-amplification}, and \ref{thm:flagship-inertia} to the specified new input $(X',L')$. The one-dimensional original Gram matrix is $(-1)$. The actual Schur correction of Corollary~\ref{cor:generic-amplified-packets} gives \eqref{eq:sequential-gram}; subtracting a positive semidefinite matrix from a negative definite one preserves negative definiteness. The same corollary gives equality of the generic Chow classes before and after correction, and their independence. The residual index formula gives \eqref{eq:sequential-index}.
\end{proof}

The main term in \eqref{eq:sequential-index} is $n\nu(X')/2$. There is no equality asserted between $\nu(X')$ and the index of an arbitrary fourfold from which the construction began. Likewise, the fixed cycle in \eqref{eq:sequential-classes} is the normalized output $u'$. The descent proof may reselect a primitive negative basis at each ground-field step. It supplies no correspondence that transports an arbitrary initially marked Chow class through all those steps with an exact left inverse.

\subsection{Three levels of preservation}

On a fixed carrier, the correspondences give the exact fourfold Gram identity
\[
 q_{Y_n}(\Phi_i z,\Phi_j w)=2e_n\delta_{ij}q_X(z,w)
\]
and actual Chow retractions to the source summand. On the generic threefold, the classes represented by those cycles are retained, but their admissible-spread Gram matrix is the Schur complement \eqref{eq:intro-schur}. Across the preceding prime-field descent, what is retained is a lower bound for negative dimension; the chosen classes can change. These conclusions have different mathematical content.

A commutative diagram expressing preservation of an originally specified cycle across the entire ground-field descent would require additional maps and identities. Neither the existence of a negative line at each stage nor equality of dimensions supplies such a diagram. The independent theorems above and Corollary~\ref{cor:sequential-witness} exhaust the compatibility used in this article.

\subsection{Where further information must enter}

The residual correspondence is
\[
 Q_n=\Pi^-_{Y_n}-\sum_{j=1}^{n/2}E_j.
\]
Once these actual correspondences are fixed, $r_n$ is the negative index of their residual numerical image. The orthogonal decomposition proves its nonnegativity as an integer, not positivity of the residual quadratic form. Neither choosing a higher-degree pencil nor counting fewer nodes changes the fixed anti-invariant primitive index of the carrier. Any useful upper estimate must therefore control the residual form or the full admissible pairing by an additional argument.

Theorem~\ref{thm:flagship-inertia} also shows what a genuine negative example would mean. A positive value of $I_n$ would produce an actual primitive rational cycle with negative square on the smooth fourfold $Y_n$, rather than a negative divisor direction that disappears on imposing primitivity. Conversely, the vertical and exceptional terms whose signs were computed in Section~\ref{sec:generic-pairing} cannot themselves supply such an example. No such cycle is constructed here.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

\end{document}